\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.08in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Divisor Volumes Beyond the Field of Periods},
 pdfauthor={Sayed Barez},
 pdfsubject={Divisor volumes, Kontsevich-Zagier periods and algebraic independence}}
\newtheorem{thm}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\1}{\mathbf 1}
\newcommand{\Rho}{\mathcal R}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Tr}{Tr}
\allowdisplaybreaks[1]
\title{\LARGE Divisor Volumes Beyond the Field of Periods}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct a smooth projective variety rational over $\mathbb Q$ and a big integral Cartier divisor whose volume is transcendental over the field generated by all Kontsevich--Zagier periods. This gives a negative answer to the question raised by K\"uronya at Oberwolfach in 2010. On the same variety the volumes of the primitive integral combinations of two fixed divisors in a two-dimensional cone are algebraically independent over that field. We prove a transcendence degree bound for the values and derivatives of the volume function along a segment. The construction converts counts of integer solutions into dimensions of complete spaces of sections by means of a rational elliptic surface and a toric bundle.
\end{abstract}

\section{Introduction}

Let $K\subset\C$ be the field generated by the Kontsevich--Zagier periods \cite{kz}. For a
line bundle $L$ on a projective variety $X$ of dimension $d$, write
\[
          \vol_X(L)=\limsup_{m\to\infty}
                    \frac{d!}{m^d}\dim H^0(X,L^{\otimes m}).
\]
We use the same notation for divisors and the continuous homogeneous extension to real
numerical classes. At the 2010 Oberwolfach workshop on linear series, K\"uronya asked whether
every line bundle on a smooth projective variety has volume a period \cite[p.~2637]{ow}.

\begin{thm}\label{thm:one}
There exist a smooth projective variety $X$ rational over $\Q$ and a big integral Cartier
divisor $L$ on $X$, defined over $\Q$, for which $\vol_X(L)$ is transcendental over $K$.
\end{thm}

Extension of the base field preserves the dimensions of the spaces of sections. Thus the same
example answers the question over $\C$. The distinction between transcendence over $\Q$ and
transcendence over $K$ matters here. K\"uronya, Lozovanu and Maclean \cite[\S3]{klm} obtain a
transcendental volume formula on a fourfold. Many transcendental numbers, including $\pi$,
are themselves periods. The volume in Theorem~\ref{thm:one} lies outside the algebraic
closure of $K$ in $\C$.

\begin{thm}\label{thm:jets}
There are a smooth projective $\Q$-rational variety $X$ and integral Cartier divisors $A,B$
over $\Q$ such that $A+pB$ is big for $0\le p\le1$ and
\[
                         f(p)=\vol_X(A+pB)
\]
extends holomorphically to a connected complex neighborhood $U$ of $[0,1]$. For any distinct
$z_1,\ldots,z_s\in U$ and integers $r_i\ge0$,
\begin{equation}\label{eq:jets}
 \trdeg_K K\bigl(z_i,f^{(a)}(z_i)\mid
             1\le i\le s,\ 0\le a\le r_i\bigr)
          \ \ge\ \sum_{i=1}^s(r_i+1).
\end{equation}
\end{thm}

\begin{cor}\label{cor:rays}
Put $D_1=3A+B$ and $D_2=3A+2B$. The numbers
\[
        \vol_X(mD_1+nD_2),\qquad
        m,n\in\Z_{\ge0},\quad \gcd(m,n)=1,
\]
are algebraically independent over $K$. In particular $L=D_1$ gives Theorem~\ref{thm:one}.
\end{cor}
\begin{proof}
Distinct primitive pairs give distinct rational numbers
$p=(m+2n)/(3m+3n)$. The indicated volume is
$(3m+3n)^{\dim X}f(p)$. Apply \eqref{eq:jets} with all orders zero. The two classes are
numerically independent. Indeed, proportional nonzero rational classes have rational
proportionality factor, so proportionality here would give a rational ratio of volumes.
\end{proof}

\subsection*{Structure of the proof}

A volume is a limit of counts, so we first construct counts with an arithmetic property and
then realize their weighted sum using complete linear series. The intermediate expression has
the form
\[
           \sum_{w,n} b_w^D\,c_{w,n}\,T(p,c_w)\,W_n.
\]
Here $w$ indexes a sequence of sums, which we call rows, and $n$ indexes terms within a row.
The integers $c_{w,n}$ count accepting computations. The numbers $W_n$ are explicit elements
of $\Q(\sqrt8)$ and $T$ is a rational function. There are three reasons for this choice.

First, a putative polynomial relation over $K$ can be tested by its residues modulo one at
selected scales. Sections~\ref{sec:cube}--\ref{sec:rows} construct the counts so that the
relation would force two quantities differing by half an integer modulo one to approach each
other. The residue calculation distributes a large polynomial coefficient over many short
computations. For Theorem~\ref{thm:one} a single row suffices, as shown in
Section~\ref{sec:single}. The passage to Theorem~\ref{thm:jets} uses
Section~\ref{sec:family}, where the distinct poles of $T$ give simultaneous control at all
complex arguments in a half-plane.

Second, the geometry counts \emph{all} integer solutions of a fixed list of quadratic
inequalities. Section~\ref{sec:count} represents the number of accepting paths up to one
fixed positive integer factor. A height inequality on a rank-one elliptic curve has one
solution in each coset of a fixed subgroup. It makes the multiplicity independent of the
input even when the allowed range of the coordinates increases. Sections~\ref{sec:pell}
and~\ref{sec:integral} sum the repeated Pell solutions exactly, including every term of the
denominator of $W_n$.

Finally, on a rational elliptic surface a fourth derivative of an integrated volume is a sum
of point masses. Sections~\ref{sec:surface}--\ref{sec:polytope} turn the integer sum into an
integral of a nonnegative weight on a rational polytope. The signed terms introduce a
background polynomial whose coefficients are rational because the relevant first and second
moments can be integrated separately. Sections~\ref{sec:geometry} and~\ref{sec:finish}
identify the resulting integral, up to a positive rational factor, with the volume of a
complete linear series.

\section{Period coefficients}\label{sec:cube}

Let $\mathcal C$ be the set of real numbers of the form
\begin{equation}\label{eq:cube}
       \alpha=\int_{[0,1]^d}\frac{F(x)}{D(x)}\,dx,\qquad
       F,D\in\Z[x_1,\ldots,x_d],\quad D>0\text{ on }[0,1]^d .
\end{equation}
Taking disjoint sets of variables shows that $\mathcal C$ is a ring. The strict inequality on
the closed cube is important for both estimates below.

\begin{lem}\label{lem:cube}
We have $K=\operatorname{Frac}(\mathcal C)(i)$.
\end{lem}
\begin{proof}
Every member of $\mathcal C$ is a period. Conversely, it suffices to treat an absolutely
convergent integral of a rational function with rational coefficients over a rational
semialgebraic set. Remove lower-dimensional pieces. In projective space resolve the union of
the hyperplane at infinity, the zero and pole divisors and the hypersurfaces determining
signs. Use embedded resolution over $\Q$, with simple normal crossings and an isomorphism off
that union \cite[Theorems~1.6 and 1.10]{bm}. At a point in the closure of an included real
chamber the pulled-back top form is regular. Indeed it is a monomial times a unit times
coordinate volume. A negative exponent would contradict absolute integrability on an incident
orthant.

The closures, oriented on their interiors by the original coordinates, give a compact
relative top chain with boundary in the resolved divisor. Choose a compatible semialgebraic
triangulation with a simplex-preserving $C^1$ reparametrization \cite[Theorems~2.2 and
3.1]{os}. We explain how to replace the chain by cubes parametrized by nonsingular algebraic
functions over $\Q$.

Locally one can choose \'etale coordinates over $\Q$ in which each incident divisor is a
coordinate hyperplane. Take local equations of the components and complete their
differentials to a basis with affine coordinate differentials. On small real coordinate balls
the inverse branches solve square polynomial systems over $\Q$ with invertible Jacobian in
the unknowns. This follows by taking independent defining equations in a smooth affine chart
and adjoining the coordinate equations.

Subdivide the triangulation finely. Replace a vertex by a nearby point with rational chart
coordinates on all the required hyperplanes. Inductively replace a simplex by the cone in its
chart over its already replaced boundary, from a point with rational chart coordinates near
the simplex and on each component containing it. In normalized cubical chains the linear
interpolation defining a cone $C$ satisfies $\partial C+C\partial=1$ on positive-dimensional
chains and on degree-zero chains of augmentation zero. Parametrize the old simplices by
cubical chains as well, by coning from the first vertex over the opposite face in the
standard simplex. If $a,a'$ denote the original and replacement maps and $H$ has been
constructed on the faces of $\sigma$, cone the cycle
\[
                 a(\sigma)-a'(\sigma)-H(\partial\sigma)
\]
to define $H(\sigma)$. This gives a relative chain homotopy. All cones and homotopies fit
inside the chosen charts for sufficiently fine subdivision. Indeed choose a finite cover by
smaller coordinate balls compactly contained in larger ones. By induction on dimension the
diameters of the constructed pieces tend uniformly to zero with the mesh and the errors at
the chosen centers, by uniform continuity on the larger closed balls. In a component
containing a simplex, the same argument takes place in the corresponding coordinate
hyperplane. Stokes' theorem now gives the same integral, since the top form is closed and
restricts to zero on the boundary components.

The densities on the new cubes have the form $g(u,y(u))$ for a polynomial $g$ over $\Q$ and a
system $B(u,y)=0$ over $\Q$ with invertible $y$-Jacobian. Compositions give block triangular
Jacobians. Rational operations with nonvanishing denominators, including the derivatives
given by implicit differentiation, can be included by introducing further unknowns.

On sufficiently small rational subboxes replace $y$ by $c+rz$ and left multiply $B$ by $1/r$
times a rational approximation to its inverse Jacobian. The system becomes
\[
       H(u,z)=z-E(u,z)=0,\qquad
       \|E\|_\infty<1/8,\qquad \|\partial_z E\|_\infty<1/4
\]
on the closed unit complex polydisc in $z$, with the intended root inside. Choose the inverse
approximation first, then a small rational $r>0$, and then rational center errors and box
sizes sufficiently small compared to $r$. Compactness gives a finite subdivision. Here the
matrix norm is the induced norm.

For fixed $u$ the desired value is the normalized contour integral
\[
   \frac{1}{(2\pi i)^l}
      \int_{|z_j|=1}
      \frac{g(u,c+rz)\det(\partial_zH)}
           {H_1\cdots H_l}\,dz_1\cdots dz_l .
\]
Indeed shrink the radii to $1/2$, then use the inverse of $z-tE(u,z)=w$ on $|w_j|=1/2$ for
$0\le t\le1$. Contraction gives this inverse on the closed polydisc of radius $1/2$, and
along the tori $|H_j|\ge1/2-1/8$. At $t=1$ change variables to $w=H(u,z)$ and apply the
Cauchy formula in each variable.

Parametrize each original circle by the two arcs $z=\pm(1+iv)/(1-iv)$ for $-1\le v\le1$. The
measure $dz/(2\pi iz)$ becomes $dv/(\pi(1+v^2))$, with the extra $z$ absorbed in the
integrand. Multiplication by conjugate denominators and affine rescaling express the real
part as a sum of integrals of the form \eqref{eq:cube} divided by $\pi^l$. Since
$\pi=4\int_0^1(1+v^2)^{-1}\,dv$, this proves the claim.
\end{proof}

\begin{lem}\label{lem:time}
Each fixed $\alpha\in\mathcal C$ admits a deterministic approximation to absolute error
$2^{-b}$ in time $O((b+1)^C)$ with one absolute exponent $C$. The program and the implied
constant can depend on $\alpha$.
\end{lem}
\begin{proof}
Choose an integer $L>\max D$, $P=1-D/L$, and define
\[
 G(T)=\int_{[0,1]^d}\frac{F(x)}{1-TP(x)}dx=\sum_{j\ge0}g_j T^j .
\]
Its coefficients are rational and $G(1)/L=\alpha$ with geometric convergence. On every closed
face $S$, including the cube, take over $\mathbb Q(T)$ the affine coordinate space of the
face with $1-TP$ inverted. Take the sum of the spaces of algebraic top forms on those affine
opens modulo the relations identifying $d\eta$ on a face with the oriented restrictions of
$\eta$ to its facets, for every form of degree one lower. The quotient has finite dimension.
Filter by face dimension. Each successive quotient is a quotient of a sum of top de Rham
cohomologies of smooth affine opens, finite by embedding $\mathbb Q(T)$ into $\mathbb C$ and
applying algebraic de Rham comparison \cite[Theorem~1]{gro}. Extension of scalars is exact.
Stokes annihilates the relations as meromorphic germs of integrals near zero, since only
powers of $1-TP$ and rational functions of $T$ occur as denominators. Thus the successive
$T$-derivatives of the original top form give a linear differential equation for $G$ over
$\mathbb Q(T)$. Clearing denominators and comparing coefficients gives a fixed nontrivial
linear recurrence with polynomial coefficients for $g_j$. Indeed for any fixed shift,
different derivative orders contribute independent falling-factorial polynomials in the
index. Start beyond the finitely many zeros of the leading polynomial and hardwire the
equation and initial data.

A product of $O(b)$ fixed-size rational transition matrices with entries of $O(\log(b+2))$
bits computes the partial sum through $O(b)$ terms. Clear a common denominator per matrix and
include a sum coordinate. The successive numerator matrices and denominators have
$O(b\log(b+2))$ bits, with constants depending on the fixed equation. The truncation constant
follows from $\max P<1$. A linear number of multiplications of integers of $O(b\log(b+2))$
bits suffices before the final division. With school multiplication, even allowing polynomial
simulation overhead, the time bound has the same exponent for every fixed recurrence.
\end{proof}

\section{Computing a residue by summing short calculations}

The approximation in Lemma~\ref{lem:time} will be used at polynomial precision. A different
calculation is needed for the fractional part of a period multiplied by a number with
exponentially many bits. We compute this fractional part as a sum over short paths.

Write $K_0=\mathbb Q(\sqrt8)$, $\mathcal O=\mathbb Z[\sqrt8]$, $\lambda=3+\sqrt8$, and use a
prime on coefficients for the second embedding.

\begin{lem}\label{lem:contract}
For any finite list of the denominators $D$ in \eqref{eq:cube} there is one $h>0$ and, for
each denominator, $A\in\mathcal O[x]$ such that
\[
 P=\lambda^h-DA,\qquad |P|,|P'|<1
\]
off the cube vertices, with both values 1 at every vertex.
\end{lem}
\begin{proof}
Choose $h$ giving $\lambda^h\equiv1\bmod D(v)\mathcal O$ at all vertices by finiteness of the
groups of units. At $v$ prescribe $A(v)=(\lambda^h-1)/D(v)$ and sufficiently large positive
integer inward first derivatives so that both residuals decrease strictly in all inward
directions. First realize these affine jets as smooth targets in the two embeddings. Taper
their residuals to zero with a smooth cutoff in small disjoint corner neighborhoods where
they have already decreased at least linearly, then solve for the targets by division by $D$.
The property persists under small $C^1$ perturbations with vertex values fixed.

Take tensor Bernstein approximations in degree $u$ per coordinate. In the unnormalized basis
$\prod x_i^{k_i}(1-x_i)^{u-k_i}$, the paired coefficients at corners and one step away
already lie in the embedding lattice for all large $u$. The latter coefficients are $u$ times
the vertex value plus the corresponding derivative because the targets are locally affine
there. Round all remaining pairs to this lattice. In the normalized basis the coefficient
errors are $O(u^{-2})$ since each relevant product of binomial coefficients is at least
$\binom u2$. First differences bound the derivative errors by $O(u^{-1})$. Ordinary tensor
Bernstein convergence in $C^1$ follows from the same first differences and uniform
continuity. This proves the lemma.
\end{proof}

\begin{lem}\label{lem:res}
Fix $\alpha$ as in \eqref{eq:cube} and contraction data $h,A$ as in Lemma~\ref{lem:contract}.
Take $n=2^m$, an exponent $E\asymp n\log n$ divisible by $h$, and $c=(b_1+b_2\sqrt8)/L$ with
bounded values in both embeddings. Suppose the integers in this representation have
polynomial bit length in $m$ with a fixed exponent, and every prime dividing $L>0$ is
$n^{O(1)}$. There is a nondeterministic calculation producing a multiset of $n^{O(1)}$
fractions $b_\tau\in[0,1)$ with
\[
                     \sum_\tau b_\tau\equiv\lambda^E c\alpha+o(1)
                                  \pmod{1}.
\]
Each successful path produces one fraction in time polynomial in $m$, with a common time
exponent for fixed input bit-length exponents. The implicit constants may depend on the fixed
data. Congruences with an $o(1)$ term are in $\R/\Z$ as $m\to\infty$.
\end{lem}
\begin{proof}
For $s=E/h$, define
\[
 G=FA\sum_{j=0}^{s-1}\lambda^{h(s-1-j)}P^j .
\]
Since $DG=F(\lambda^E-P^s)$, the integral of the coefficientwise trace of $cG$ has the
required value up to $o(1)$ by dominated convergence and $\lambda'=\lambda^{-1}$.

Let $k_0=O(n\log n)$ bound each partial degree by the elementary sum of degrees. For each
multi-index $a\in[0,k_0]^d$, the integral contributes the integer coefficient of $x^a$ in
$\Tr((b_1+b_2\sqrt8)G)$ divided by
$J=L\prod(1+a_j)$. If $J=1$ ignore this integer contribution. Otherwise guess the canonical
sorted prime factorization of $J$, verify by multiplication and deterministic primality
testing \cite{aks}. For $p^e\Vert J$ the fraction modulo one can be split into the
coefficient times $(J/p^e)^{-1}$ modulo $p^e$, divided by $p^e$, summed over those prime
powers. This follows by the Chinese remainder theorem.

Choose the least $r\ge1$ with $q=p^r>k_0+1$, so $q\le p(k_0+1)$. Let $C=r^{-1}\sum_{b\mid
r}\mu(b)p^{r/b}$ count the monic irreducibles of degree $r$ over $\mathbb F_p$, by factoring
$X^{p^r}-X$, and put $v=v_p(C)$. For each chosen prime power guess any one such irreducible
$g$, checked by divisibility into $X^{p^r}-X$ and gcds with $X^{p^{r/l}}-X$ for primes $l\mid
r$. Use its standard coefficient lift to work in
\[
 \mathcal R=(\mathbb Z/p^{e+v})[z]/(\widetilde g).
\]
The $q-1$ nonzero residue classes lift uniquely to $(q-1)$-st roots of unity by elementary
simple-root lifting. They form a group, and their power sum is zero for every nonzero
exponent of absolute value at most $k_0$. Multiply the sum by a root whose indicated power
differs from one by a unit. Guess a tuple of $d$ such roots $u$ via their residues. Summing
\[
    (q-1)^{-d}u^{-a}\Tr((b_1+b_2\sqrt8)G)(u)
\]
over the tuples recovers the required coefficient in $\mathcal R$. Take the constant
coordinate of the free module basis. The trace is formal pair arithmetic with $(\sqrt8)^2=8$
followed by twice the scalar coordinate. The geometric sum is computed by powering the
triangular matrix with diagonal $\lambda^h,P(u)$ and upper off-diagonal one. Hence no large
polynomial expansion is performed.

Multiply that constant coordinate modulo $p^{e+v}$ by the inverse of both $C/p^v$ and
$J/p^e$, and return the least residue divided by $p^{e+v}$. Indeed, if $a_*$ is the integer
coefficient, the sum over all $g$ gives, modulo one,
\[
 \frac{C\,a_*}{p^{e+v}}\,(C/p^v)^{-1}(J/p^e)^{-1}
 \equiv \frac{a_*}{p^e}(J/p^e)^{-1}.
\]
The inverses on the left are taken modulo $p^{e+v}$. This accounts for the possible
divisibility of $C$ by $p$. Each branch uses time polynomial in $m$ with a common exponent
for fixed input-size exponents. Indeed $r=O(m)$, the prime powers have polynomial bit length,
and all powering, polynomial division, lifting and factor verification use polynomially many
bit operations. For example the count $C$ can be computed by trial division of $r=O(m)$ and
ordinary integer powering. The fixed monomial and coordinate lists affect constants only.
Choose each integer or coefficient array in a prescribed binary length, with out-of-range
choices rejected. Thus a given factorization, irreducible and tuple are each counted once.
There are $n^{O(1)}$ fractions for each fixed correct descriptor, as $q=n^{O(1)}$, with at
most $q$ choices of $g$, $q^d$ tuples, and polynomially many indices in $n$.
\end{proof}

\section{Algebraically independent sums of path counts}\label{sec:rows}

For $j\ge0$ put $A_j+\sqrt8\,U_j=\lambda^j$. For $n\ge3$ choose $k$ by $A_k\le n<A_{k+1}$ and
let $a=4k,\ B_n=A_a-1$. Then $B_n\asymp n^4$, $B_n>n$, and $a\asymp\log n$. For any fixed
positive integer $R$ and rational list $d_0=1,d_1,\ldots,d_b$ put
\begin{equation}\label{eq:weight}
 W_n=\sum_{i=0}^b d_i
 \frac{\lambda^{-(R+2i)an}}{1-\lambda^{-(R+2i)aB_n}},\qquad J_n=Ran .
\end{equation}
These numbers are in $K_0$, of bit length $O(n^5)$ by direct powering and clearing
denominators. The first embedding has
$W_n=\lambda^{-J_n}(1+O(\lambda^{-2an}+\lambda^{-RaB_n}))$, and the second has
$W_n'=O(\lambda^{-Ra(B_n-n)})$. The entire denominator in this formula is needed when
recovering previous terms.

\begin{prop}\label{prop:rows}
A single nondeterministic polynomial-time machine with inputs the parameters of
\eqref{eq:weight} and integers $w,n$ has path counts $c_{w,n}$ supported on $1\le w\le n$ and
on a sequence of powers of two. For every fixed admissible parameter list the series
\begin{equation}\label{eq:row}
                   y_w=\sum_{n\ge3}c_{w,n}W_n,\qquad w\ge1,
\end{equation}
converge in both real embeddings, and the $y_w$ in the first embedding are jointly
algebraically independent over $K$. One may delete any finite initial part of each row separately.
\end{prop}
\begin{proof}
The machine receives the integer code for the parameters $R,(d_i)$, a positive row $w\le n$,
and $n$, packaged by a fixed injective polynomial pairing, for example
$(x,y)\mapsto(x+y)^2+x$. It rejects inputs outside the indicated range. It uses only stages
\[
 m_1=4,\quad m_{r+1}=2^{2^{m_r}},\qquad n_r=2^{m_r}.
\]
Recognition is polynomial-time in the input bit length by saturating all comparisons at that
length. Stage $r$ uses word number $1+\nu_2(r)$ in a direct enumeration of all finite words.
Each word occurs infinitely often. Interpret it as a polynomial $H$ in finitely many named
rows, with cube integral coefficients, a row $i$ among them, contraction data $h,A$ from
Lemma~\ref{lem:contract} and a deterministic program intended to approximate $-1/\partial_i
H(q)$ at a supplied vector $q$ to $m^2$ bits. Only row $i$ can accept. Reject a path on any
syntax error, failed check or time overrun. The counts then give the series in
\eqref{eq:row}. Write $n=n_r$ and $m=m_r$ at this stage.

\smallskip
\noindent\emph{Reconstruction of earlier terms.}
At the current stage reconstruct $q$, the vector of all earlier partial sums for the needed
rows, exactly in $K_0$ by exhaustive simulation at strictly smaller stages. Use a fixed
clocked interpreter with a recursive call to the same clocked procedure, charging nested
calls to the caller and enforcing the earlier separate time limit. More explicitly, take an
unclocked body with a code input $e$ which simulates that code on input $e$ at each smaller
stage with the smaller time cap. Fix the body code $e_*$ and define the count by simulation
of $e_*$ on $e_*$ for the current cap. The cap counts steps of the body, and may be chosen as
a power of the input length with its exponent supplied as another fixed input to every
simulation, the same at all levels. Thus no recursive call needs to compute a bound on its
own total running time. On each computation take a fixed polynomial time budget, requiring
zero padding on unused guesses if fixed-length guessing is used. For \emph{any} fixed
polynomial clock the cost of exhaustive reconstruction, even over all earlier rows, is
$2^{m_{r-1}^{O(1)}}=m_r^{o(1)}$. The entries of $q$ have $O(n_{r-1}^6)=o(m_r)$ bits
eventually, by the height of $W_n$ and the polynomial bit length of the counts. Convergence
of the series in both embeddings follows for every descriptor, including invalid ones, since
all counts are at most $2^{m^{O(1)}}$.

\smallskip
\noindent\emph{The new count.}
Let $L_m$ be the least integer at least $m^2$ such that $E=J_n-L_m$ is divisible by $h$,
rejecting if $E\le0$. Let $\rho$ be the supplied program's output with denominator $2^{m^2}$.
For valid fixed data with $\partial_i H(y)\ne0$, one such program approximates the reciprocal
with the indicated negative sign within $O(2^{-m^2})$ along late visits. This follows by
Lemma~\ref{lem:time} and a fixed number of extra bits of precision, since $q$ stays bounded
and the derivative stays away from zero. Constants may be hardwired for this one word.

Apply Lemma~\ref{lem:res} to $\lambda^E\rho H(q)$ term by term. The multipliers $\rho q^\nu$
for the finitely many monomials have bounded conjugates and denominators dividing powers of 2
times integers with $o(m)$ bits. Thus the lemma applies, with one common bit-size exponent.
Include one additional fraction $1/2$. For each produced fraction $b\in[0,1)$, produce
$\lfloor\lambda^{L_m}b\rfloor$ accepting paths by guessing an integer below that bound with
canonical fixed-length encoding. Exact floors in $K_0$ use integer square roots, and
$L_m=m^2+O(1)$ along correct fixed visits. For each fixed word with correct data these
operations eventually fit one polynomial clock whose exponent is independent of the word. Use
the common exponent of Lemma~\ref{lem:time} for the approximation programs. On these visits
the inputs to Lemma~\ref{lem:res} have $O(m^2)$ bits. The degrees and dimensions of the
integrals change the number of paths and fixed constants in the cost per path. Simulating a
fixed multitape program on a universal machine and implementing recursion incur only fixed
polynomial overhead, while full earlier reconstruction is subpolynomial for any fixed choice
of clock exponent. A sufficiently large single clock therefore works. Words with incorrect
data still contribute well-defined bounded counts.

\smallskip
\noindent\emph{Excluding a relation.}
Suppose a nonzero polynomial relation holds among finitely many $y_w$ over $K$. By
Lemma~\ref{lem:cube}, taking real or imaginary parts and clearing denominators gives a
nonzero relation $H(y)=0$ with coefficients in $\mathcal C$. Choose one of minimal total
degree. Some formal partial derivative is nonzero by characteristic zero, so minimality gives
a row $i$ with $\partial_iH(y)\ne0$. The enumeration contains this polynomial, this row, data
from Lemma~\ref{lem:contract} and an appropriate program for the reciprocal. To see that the
choice of program is legitimate, fix a positive rational lower bound for $|\partial_i H(y)|$
and an integer bound for the limiting coordinates. The approximations of Lemma~\ref{lem:time}
with a fixed extra precision then suffice by continuity and the quotient rule on this bounded
set. All such finite choices occur in the enumeration. The count is already defined using
every word, so choosing the word here does not change $y$. Along its unbounded visits the
total rounding error is $O(n^{O(1)}\lambda^{-m^2})=o(1)$, and
\[
 c_{i,n}\lambda^{-L_m}\equiv \lambda^E\rho H(q)+1/2+o(1)\pmod1,\qquad
 c_{i,n}\lambda^{-L_m}\le n^{O(1)}.
\]
Let $u=\lambda^E(y_i-q_i)$. The estimates on $W_n$, the gap to subsequent stages and the
global clock imply $u=c_{i,n}\lambda^{-L_m}+o(1)$, while $\lambda^E(y_j-q_j)=o(1)$ for every
other selected row. Taylor expansion from $q$ to $y$, using $H(y)=0$, gives
\[
 \lambda^E\rho H(q)=u+O(2^{-m^2}|u|+\lambda^{-E}|u|^2)+o(1)=u+o(1).
\]
The two congruences would now give $1/2=o(1)$ in $\R/\Z$, which is impossible. Consequently
the $y_w$ are jointly algebraically independent over $K$ for every fixed valid list of
parameters. Deleting finitely many initial terms of each row independently preserves this
conclusion because all deleted terms belong to $K_0\subset K$.
\end{proof}

\section{A holomorphic family of independent values}\label{sec:family}

\subsection{The rational kernel}

Fix a positive integer $D$, supplied as part of the program parameters. Put $u_0=-1/2$,
$\Omega=\{p:\Re p>-1/4\}$, $a_w=w+2,\ b_w=w+1,\ c_w=a_w/b_w$. For $1<c<2$ define
\begin{equation}\label{eq:kernel}
 T(p,c)=\int_{u_0}^p\int_1^c
     \frac{(p-u)^D(c-v)^D}{(u+v)^{2D+3}}\,dv\,du
  =\frac{(D!)^2}{(2D+2)!}\mathcal R_p\mathcal R_c\frac1{p+c},
\end{equation}
where $\mathcal R$ subtracts the Taylor polynomial of order $D$ at $u_0,1$ respectively. The
identity is Taylor's formula applied twice. It gives rational dependence on both parameters,
holomorphy in $p$ on $\Omega$, and effective bounds on each derivative on compact rational
boxes there, uniformly for $1\le c\le2$.

\begin{lem}\label{lem:rank}
For distinct $z_i\in\Omega$ set $N=\sum_i(r_i+1)$. For any $N+2D+2$ distinct indices $w$, the
matrix with rows indexed by $(i,j)$, $0\le j\le r_i$, and entries $\partial_p^j T(z_i,c_w)$
has rank $N$.
\end{lem}
\begin{proof}
The $N$ functions of $c$ given by $\partial_p^j T(z_i,c)$, $0\le j\le r_i$, are linearly
independent since the highest derivative in a nonzero block has an uncancelled pole at
$c=-z_i$. The fixed pole at $-u_0$ is elsewhere. Clearing
$(c+u_0)^{D+1}\prod_i(c+z_i)^{r_i+1}$ leaves polynomials of degree at most $N+2D+1$. A linear
combination vanishing at all $N+2D+2$ points must therefore be identically zero.
\end{proof}

\subsection{Choosing the starting index of each row}

\begin{prop}\label{prop:family}
For the counts of Proposition~\ref{prop:rows} there are integers $L_w\ge2$ such that
\begin{equation}\label{eq:series}
 I(p)=\sum_{w\ge1} b_w^D\beta_w T(p,c_w),\qquad
 \beta_w=\sum_{m\ge L_w} c_{w,2^m}W_{2^m}
\end{equation}
is holomorphic on $\Omega$ and satisfies \eqref{eq:jets} there with $I$ in place of $f$. A
single polynomial-time nondeterministic machine on the parameters and $w,n$ has path count
\[
  C_{w,n}=
  \begin{cases}
         c_{w,n}&n=2^m,\ m\ge L_w,\\
         0&\text{otherwise}.
  \end{cases}
\]
\end{prop}
\begin{proof}

Each $\beta_w$ is computable given $L_w,w$ and the fixed parameters. The explicit clock,
finite enumeration and $|W_n|\ll\lambda^{-J_n}$ give effective vanishing tail bounds,
including the polynomial factors $b_w^D$ when $w\le n$. The coefficients $b_w^D\beta_w$
remain algebraically independent over $K$ by Proposition~\ref{prop:rows}. In any finite sum
$g(p)=\sum b_w^D\beta_w T(p,c_w)$ over at least $N+2D+2$ indices, the field of arguments and
displayed jets has transcendence degree at least $N$ over $K$. Indeed, by
Lemma~\ref{lem:rank} we can add the coefficients complementary to an invertible $N$-column
block to that field and solve the square system over the resulting field to obtain the rest.
This works also for arguments chosen using the coefficients.

For $s$ arguments and $N$ jet entries a transcendence degree below $N$ is witnessed by $s+1$
polynomial equations over $K$ with a nonzero Jacobian minor of size $s+1$ at the tuple. Take
a maximal algebraically independent subtuple and the separable minimal polynomials of
individual remaining entries, clearing denominators. The minor on those remaining entries is
diagonal and invertible. Conversely such a minor forces the degree bound by differentiating
in the space of K\"ahler differentials of the generated field over $K$. Its dimension equals
the transcendence degree, and the $s+1$ independent relations leave dimension at most $N-1$.

By Lemma~\ref{lem:cube} the elements of $K$ can be enumerated with certified approximations.
Subdivide the cube into rational boxes until interval evaluation certifies a positive lower
bound for $D$, then approximate the integral by interval sums. A denominator of a field
fraction is admitted as soon as its absolute value has a certified positive lower bound. Run
these searches in parallel by giving each pending search successively more steps. Equality
testing is unnecessary.

Enumerate all $s,r_i$, products $\mathcal B$ of pairwise disjoint closed rational rectangles
with interiors in $\Omega$ and closure still in $\Omega$, systems $P_j$ of $s+1$ polynomials
over $K$, Jacobian minors $\Delta$ and rational $\epsilon>0$. For the vector $w_g$ of
arguments and indicated jets seek
\begin{equation}\label{eq:min}
   \min_{z\in\mathcal B}
        \max\big(\max_j |P_j(w_g(z))|,\ \epsilon-|\Delta(w_g(z))|\big)>0.
\end{equation}
At stage $j$ activate the next $N+2D+2$ rows, assigning large enough $L_w$ that the sum of
their absolute coefficient values is at most the current rational budget $\eta_j>0$,
initially 1. The finite sum on all activated rows now passes \eqref{eq:min} by the preceding
rank argument and compactness. A certified positive lower bound is found by interval
subdivision, since the finite list of coefficients and the rational kernels admit uniform
approximations. Bound first partials of the polynomial tests on a box enlarged by one to get
a tolerance $\rho>0$ on jet perturbations. Let $C_j\ge1$ bound the required kernel
derivatives on these rectangles for all $c\in[1,2]$. Choose $0<\eta_{j+1}<\eta_j/4$ with
$2C_j\eta_{j+1}<\rho$. This protects each test against the entire later tail. The sum
\eqref{eq:series} converges normally on compacta of $\Omega$, with every jet. A failure of
\eqref{eq:jets} for $I$ would violate \eqref{eq:min} on some rational rectangles at a
positive rational threshold. Hence \eqref{eq:jets} holds for $I$ throughout $\Omega$.

\smallskip
\noindent\emph{The time bound.} Use a separate deterministic program that records when it
activates each row. A simulator counts its logical steps and supplies the current step number
at an activation. Reading or copying such a counter takes polynomial overhead in the
simulated time. Set $L_w$ equal to the step number at which that row is activated, delaying
if necessary until the effective budget bound holds for all later steps. Its coefficient
evaluations use only the ungated machine of Proposition~\ref{prop:rows} and already recorded
thresholds. Hence the schedule never requires simulating a future activation to evaluate a
coefficient. At input $n=2^m,w$ a new machine simulates only the first $m$ steps of the
schedule, with bookkeeping and logging implemented in polynomial time in $m$ and input
length. It rejects unless $w$ is already active, then runs the original count. This yields
exactly $c_{w,n}\mathbf1_{\{m\ge L_w\}}$. A stage may take arbitrarily long because
membership in the first $m$ steps is the only test required. A fixed interpreter runs the
schedule, the original count uses its own fixed clock, and the common integer parameter code
is input data. No polynomial exponent in the bounded simulation depends on the eventual
values of the numerical parameters.
\end{proof}

\section{Counting all integer witnesses}\label{sec:count}

\begin{prop}\label{prop:counts}
Fix a nondeterministic polynomial-time machine on a positive integer $x$ in binary. There are
an integer $\gamma>0$ and a fixed finite system of weak integral polynomial inequalities of
degree at most two in $x$ and auxiliary integers with the following property. For all
sufficiently large $x$ the total number of integer solutions in the auxiliary variables
equals $\gamma$ times the number of accepting paths. Every solution has bit length polynomial
in the bit length of $x$.
\end{prop}

The distinction between a count inside a prescribed box and the total count becomes important
in Section~\ref{sec:pell}, where the same computation is used with infinitely many outer
bounds. We adapt the two-pair power test, Pad\'e calculation and simultaneous residue method
of Ganz \cite[\S\S3.1--3.6]{ganz}. We give the details to track the number of choices at each
step. The change that controls the total count is a pair of inequalities on a rank-one
elliptic curve. Their solutions occur with a constant multiplicity given by a subgroup index.

\subsection{A height inequality with constant multiplicity}

Take the elliptic curve $E:y^2=x^3-25x$ with origin $O$ at infinity, $P=(-4,6)$, and
$H(Q)=\max(|A|,B)$ for reduced abscissa $A/B$, with $H(O)=1$. We first establish the rank and
the height bounds used below. Put
\[
 h(Q)=\lim_{j\to\infty}4^{-j}\log H([2^j]Q).
\]
Duplication acts by
\[
 [(A^2+25B^2)^2:4AB(A^2-25B^2)] .
\]
Before reduction the larger absolute coordinate is between $H^4$ and $676H^4$. The gcd is at
most $4\cdot25^2\cdot50^2$ by taking greatest common divisors with $4,A,B,A^2-25B^2$
individually, using coprimality of $A,B$. Thus the logarithmic error for doubling is below
16. The differences of successive terms in the definition of $h$ are bounded by
$16\cdot4^{-j-1}$, so the limit exists, $h(2Q)=4h(Q)$, $h\ge0$, and $|h-\log H|<6$. As
$H(2P)=1681$, $h(P)>1/4$, and $P$ has infinite order.

\paragraph{The parallelogram law.} For $E_b:y^2=x^3+bx,\ b=-25$, let $[A:B],[C:D]$ be
primitive abscissas of $Q,R$, with infinity represented by $[1:0]$. The two projective
abscissas of $Q\pm R$ are the roots of the binary quadratic with coefficient vector
\[
 ((AD-BC)^2,\ -2(AD+BC)(AC+bBD),\ (AC-bBD)^2).
\]
This follows by adding and multiplying the chord formulas, with the diagonal case given by
doubling. These forms have no simultaneous zero on $\mathbb P^1\times\mathbb P^1$ over
characteristic zero. The first entry would make the points equal. At a finite common value
$x$ the last would impose $x^2=b$, incompatible with the middle entry $-4x(x^2+b)$, and at
infinity the last is nonzero. Their common divisor on primitive pairs is therefore bounded by
a fixed constant. Indeed in each of the four affine charts the unit ideal identity for the
three polynomials over $\mathbb Q$, after clearing denominators, gives a nonzero integer. At
a prime choose a chart by dividing by a unit coordinate in each primitive pair. The valuation
of the common divisor is bounded by that of the corresponding integer, hence by that of the
product of all four integers. Equivalently the needed unit ideal identities follow by the
elementary univariate gcd on the diagonal.

By compactness after normalizing each vector to real sup norm one, the maximum absolute
coefficient is comparable to $H(Q)^2H(R)^2$. Factoring the primitive polynomial into its two
primitive integral linear forms gives instead a maximum comparable to $H(Q+R)H(Q-R)$, by
Gauss's lemma and the same compactness applied to multiplication of nonzero linear forms.
Consequently the logarithmic parallelogram error is $O(1)$. Apply this to $[2^j]Q,[2^j]R$ and
divide by $4^j$ to obtain
\[
 h(Q+R)+h(Q-R)=2h(Q)+2h(R).
\]
In particular $h(mQ)=m^2 h(Q)$ by recurrence, and adding torsion leaves $h$ unchanged by
multiplying by its order. Bounded-height sets are finite by the comparison with $\log H$.

\paragraph{Rank one.}
For $E_b:y^2=x^3+bx$ use the isogeny to $E_{-4b}$ sending $(x,y)$ to $(x+b/x,y(1-b/x^2))$.
The reverse isogeny uses the same formula with the new parameter followed by scaling the
coordinates by $1/4,1/8$. These maps extend at the omitted points by sending the origin and
$(0,0)$ to the origin. They compose to doubling by substitution. The square class of $x$,
with values $1,b$ at the origin and $(0,0)$, is multiplicative by the chord law. For a
nonvertical line the abscissas multiply to its squared intercept, and when this is zero the
other two multiply to $b$. Opposite points have the same class. Its kernel on the target is
the image of the isogeny, since for square nonzero abscissa $s^2$ one solves $x+b/x=s^2$ with
discriminant $s^4-4b=(y_{\rm target}/s)^2$, choosing $y=\pm sx$. The zero abscissa lifts
precisely for $-b$ square. The reverse statement follows by scaling.

On $E=E_{-25}$ the classes are among $1,-1,5,-5$, and on $E_{100}$ among $1,2,5,10$, by
valuations at primes away from $b$ and positivity for $b=100$. On the latter, 5 occurs at
$(5,25)$. Class 2 would require $s^2=2m^4+50n^4$ with $m,n$ coprime, by writing $x=2m^2/n^2$.
Reduction modulo 5 gives $5\mid m,s$, and reduction after division by 25 gives $5\mid n$,
impossible. Thus the product of the image sizes is at most 8. This product is $|E(\mathbb
Q)/2E(\mathbb Q)|$, by taking successive indices for the two maps and observing that the
reverse kernel is in the first image via $(5,0)$. Finite generation follows already. Take a
finite list of representatives $T$ for this quotient. For $Q=T+2R$ the parallelogram gives
$h(R)\le(h(Q)+h(T))/2$. If $h(Q)$ exceeds every representative height, descent to $R$
strictly decreases height. There are only finitely many points below any fixed height, so the
representatives together with points up to their maximum height generate the group. By the
structure theorem and full rational two-torsion this quotient therefore has size
$2^{2+\operatorname{rank} E}$. The upper bound 8 and nontorsion point give rank one.

\paragraph{Counting the solutions.}
Choose $G=8P$, $a=h(G)>16$, and the fixed positive integer $b_0=[E(\mathbb Q):\langle
G\rangle]$. For $V$ a large positive integer impose on a rational point $Q$
\begin{equation}\label{eq:crossing}
 H(Q)<V H(Q-G),\qquad H(Q+G)\ge V H(Q).
\end{equation}
Write $Q=tG$ in $E(\mathbb Q)\otimes\mathbb Q$. Then
\[
 \log(H(Q+G)/H(Q))=a(2t+1)+e,\qquad |e|<12.
\]
Adding $G$ increases the logarithmic ratio by at least $2a-24>0$. Along each coset the ratio
tends to zero in the negative direction and infinity in the positive direction. Hence
\eqref{eq:crossing} has exactly $b_0$ solutions, one per coset, including at a threshold
equality. For every solution $t=(\log V)/(2a)+O(1)$ and
\[
 \log H(Q)=\frac{(\log V)^2}{4a}+O(\log V).
\]
Use signed integers throughout. Rational points are coded with reduced numerator and positive
denominator, and a distinct origin code. All rational arithmetic uses reduced results with
cross multiplication. To specify a greatest common divisor, divide by a proposed positive
common factor and require the reduced pair to be coprime, using separate cases for zero
entries. Coprimality is checked by the unique modular inverse in the standard residue
interval, with its exact quotient, treating modulus one separately. For a fixed abscissa the
equation bounds the ordinate bit length by $O(1+\log H)$ by taking reduced squares. Addition,
doubling, vertical lines, maxima and exceptional points are disjoint cases. In particular,
distinct encodings of the same rational point are excluded. A finite list of disjoint cases
is implemented by binary selectors summing to one, multiplying each condition by the relevant
selector and setting inactive auxiliary variables to zero. Every deterministic subcalculation
is thus unique and costs at most a fixed multiple of the largest input bit length.

\subsection{An internal bound and exact powers}

Iterate \eqref{eq:crossing} a fixed $j$ times starting with $V=x+10$, using the output height
as the next $V$. The final height $W$ has bit length $\Theta((\log x)^{2^j})$ uniformly in
all $b_0^j$ choices. For sufficiently large $x$, $\log_2 W<x-3$. We require the auxiliaries
in the subsequent calculations to lie in $[-W,W]$. All intended calculations below use at
most a fixed polynomial in the input bit length. Choose $j$ only after this polynomial is
specified. Each calculation is independent of the choice of $W$. The bound $W$ will serve
only to exclude unintended large solutions.

We give a test with unique auxiliary integers of $y=g^e$, $g\ge2,\ e\ge0,\ y\ge0$. For
$C\ge4$ let $U_0=0,U_1=1,U_{k+2}=CU_{k+1}-U_k$. The solutions of
\[
 0\le v<t,\qquad v^2-Cvt+t^2=1
\]
are exactly $(U_k,U_{k+1})$. For $v>0$ replace the pair by $(Cv-t,v)$, using $t(Cv-t)=v^2-1$
to descend. Thus $U_{k+1}\ge2^k$ and $U_k\equiv k\bmod(C-2)$.

Use a first pair $(v_0,t_0)$ at $C_0=x+e+g+10$ and require $v_0\equiv e\bmod(C_0-2)$. Use a
second pair $(v,t)$ at
\[
 C=x+e+y+t_0+g^2+10,\qquad M=Cg-g^2-1,
\]
with $v\equiv e\bmod(C-2)$, $y\equiv t+(g-C)v\bmod M$. Both indices are less than $x$ by the
bound $W$, so both equal $e$. Modulo $M$, $g^2=Cg-1$, whence $U_{e+1}+(g-C)U_e\equiv g^e$ by
recurrence. The recurrence and $C_0-1\ge g$ give $t_0\ge g^e$. Since $M>\max(t_0,y)$, the
test is exact. All quotients are uniquely specified. When $e$ and the bit length of $g$ are
polynomial in the input bit length, both pairs and both bases have polynomial bit length.
Bases 0 or 1 are handled separately if needed.

Every variable exponent below has polynomial \emph{value} on intended witnesses. The large
exponents $T$ in the formal series of Section~\ref{sec:pade} are never used in a power test.
Binary length is enforced by $2^{d-1}\le z<2^d$ for $z\ge1$ using this test. The argument for
soundness used only the bound $W$ and works even for proposed values far outside the intended
bit costs.

\subsection{Binomial coefficients with a large upper index}\label{sec:pade}

Let $U\ge1,T\ge0$ be integers, where $U$ and the bit length of $T$ are polynomial in the
input bit length. We need the integer
\[
 W_{U,B}(T)=\sum_{i=0}^U\binom Ti B^{U-i}
\]
for a prescribed integer $B\ge2^{100\nu^3}(T+1)^{U+4}$, $\nu=U+2$. It has polynomial bit
length if $B$ does. The bound on $B$ ensures that its residue modulo $B$ is exactly $\binom
TU$. The case $T=0$ is direct.

\paragraph{A rational approximation to a logarithm.}
For integers $a,b>0$ write $z=a/b$. We will use only $z\ge\sqrt B$, with either $b=1$ or $b$
a power of two larger than $2\nu$ and $a$ odd. Put
\[
 P_j(t)=\frac1{j!}\frac{d^j}{dt^j}\{t^j(1-t)^j\},\quad
 \pi_j=P_j(-z),\quad p_j=b^j\pi_j
   =\sum_{k=0}^j\binom jk^2a^k(a+b)^{j-k}.
\]
The last identity follows by the product rule. Compute $p_j$ for $j=\nu,\nu-1$ as digit $j$ of
$((1+aR)(1+(a+b)R))^j$ in base $R=1+((1+a)(1+a+b))^j$. All coefficients are smaller than the
base. This uses a fixed number of powers, quotients and remainders.

For the proof only define
\[
 \epsilon_j=\int_0^1\frac{P_j(t)}{z+t}\,dt
  =\int_0^1\frac{t^j(1-t)^j}{(z+t)^{j+1}}\,dt
  =\pi_j\log(1+1/z)-\kappa_j .
\]
The first equality between integrals follows by parts. Polynomial division shows that
$\kappa_j$ is a polynomial in $z$ of degree less than $j$, with denominators dividing $j!$.
The polynomial $\pi_{\nu-1}\kappa_\nu-\pi_\nu\kappa_{\nu-1}$ is constant $2/\nu$. Indeed it
equals $\pi_\nu\epsilon_{\nu-1}-\pi_{\nu-1}\epsilon_\nu$, whose limit at infinity is
$\binom{2\nu}{\nu}\mathrm B(\nu,\nu)=2/\nu$. Write $q_j=b^j\kappa_j$.

Require integer $L,q,q'$ satisfying
\[
 \nu(p_{\nu-1}q-p_\nu q')=2Lb^{2\nu-1},\quad
 1\le L\le2^{\nu^2},\quad 0\le aq\le bLp_\nu,\quad
 \gcd(L,q,q')=1 .
\]
Taking $L$ the least common denominator of $q_\nu,q_{\nu-1}$ and $q=Lq_\nu,q'=Lq_{\nu-1}$
works. Here $f=\nu!\le2^{\nu^2}$ clears both denominators, $\pi_\nu\ge z^\nu$, and
\[
 0<\log(1+1/z)-\kappa_\nu/\pi_\nu<z^{-2\nu-1}.
\]
Conversely $q-Lq_\nu,q'-Lq_{\nu-1}$ equal a common rational multiple $\sigma$ of
$p_\nu,p_{\nu-1}$. Put $g=\gcd(p_\nu,p_{\nu-1})$. Then $f g\sigma\in\mathbb Z$ and $g\mid
2fb^{2\nu-1}$. For $b>1$ the valuation at 2 of $p_\nu$ equals that of $\binom{2\nu}{\nu}$
since $p_\nu\equiv a^\nu\binom{2\nu}{\nu}\bmod b$. By summing the floor differences in the
factorial valuation, the 2-part of that binomial is at most $2\nu<b$. Thus $g\le4\nu f$ in
either case. Since $0\le q/(Lp_\nu),q_\nu/p_\nu\le1/z$, the bound $|\sigma|\le L/z<(4\nu
f^2)^{-1}$ forces zero. Primitivity gives the unique least denominator. Thus the rational
number $\Lambda(z)=q/(Lp_\nu)$ is encoded uniquely on the required inputs.

To check strict decrease, use the smooth expression
$\Lambda=\log(1+1/z)-\epsilon_\nu/\pi_\nu$ on the real interval $z\ge\sqrt B$. The absolute
derivative of the residual is at most $(2\nu+1)z^{-2\nu-2}$, by differentiating the integral
and using the nonnegative coefficients of $\pi_\nu$. Thus $-2/z^2<\Lambda'(z)<0$.

\paragraph{Recovering the truncated binomial sum.}
Let $b=2^{(U+6)\ell(B)}$, with $\ell$ the bit length. Select the unique odd positive $a$ with
\[
 a-2\ge b\sqrt B,\qquad
 \Lambda(a/b)\le T\Lambda(B)<\Lambda((a-2)/b).
\]
The first admissible predecessor is at most $\sqrt B+2/b$, where $\Lambda>T/B$ by the error
bound and $T\le B^{1/5}$. The values decrease to zero. Also $T\Lambda(B)\ge1/(3B)$, so the
crossing occurs by $4B+2/b$. All tests are rational after squaring the first inequality with
the sign imposed. The distance between consecutive values is at most $4/(bB)$. Therefore
\[
 |\log(1+b/a)-T\log(1+1/B)|
 \le B^{-\nu-1/2}+4/(bB)+T B^{-2\nu-1}<2 B^{-U-2}.
\]
Both logarithms are at most one. Consequently $B^U(1+b/a)$ differs from $B^U(1+1/B)^T$ by
less than $6/B^2$. The missing tail of the latter after degree $U$ has size at most
$2T^{U+1}/B<1/8$ by a geometric series. Unique nearest-integer rounding thus returns
$W_{U,B}(T)$. It requires no actual logarithm.

For $\binom TU$ alone choose $B$ equal to the lower bound. When $B\equiv1\bmod Q$ is required
take one plus $Q$ times this bound. We also obtain $U!$ uniquely. For $U\ge2$ take
$T=U^{U+3}$ and compute $\lfloor T^U/\binom TU\rfloor$. The product $\prod_{i<U}(1-i/T)$ lies
between $1-U^2/(2T)$ and one, so the quotient exceeds or equals $U!$ by less than
$U!U^2/T<1$. All exponents used in the tests have polynomial value and the indicated
witnesses have polynomial bit length.

\subsection{Ordering the binary positions}\label{sec:bits}

Let $s$ be the required number of bits in a tableau. Take $U=(s+10)^3$ (increasing the fixed
additive constant if needed). There are at least $s$ primes $p$ in $(U,2U)$ for all large
$s$, by the elementary lower bound $\gg U/\log U$. Indeed if $\vartheta(t)=\sum_{p\le t}\log
p$, the bound $\binom{2l}l\le4^l$ and dyadic subdivision give $\vartheta(t)\le
2t\log2+O((\log t)^2)$, using $l=\lfloor t/2\rfloor$ and at most one extra prime per step.
Now $\binom{2U}U\ge4^U/(2U+1)$. Primes up to $\sqrt{2U}$ contribute logarithm at most
$\sqrt{2U}\log(2U)$ by the factorial valuation bound. Larger primes contribute at most once
and those in $(2U/3,U]$ contribute zero. Subtract $\vartheta(2U/3)$ to get the required
positive linear lower bound on $\vartheta(2U)-\vartheta(U)$.

Recover $M=\prod_{U<p<2U}p$ as the quotient of $\binom{2U}U$ by its gcd with $(U!)^{2U}$. The
valuation formula proves this since primes above $U$ occur once and all lower contributions
divide the power. Let
\[
 w=8U^2,\quad k=w^2,\quad Q=M^{2k}.
\]
All residues modulo $Q$ use their least nonnegative representatives. An integer $T$ in this
range satisfies $\binom TU\equiv0\bmod Q$ precisely when in each component modulo $p^{2k}$
its value is some $i_p\in[0,U)$. Indeed $U!$ is a unit and at most one factor of the falling
product can be divisible by $p$. Conversely each choice has one representative by the Chinese
remainder theorem.

Construct a residue $P=U+T'$ modulo $Q$ with $T'$ of this restricted kind and $P\equiv0\bmod
M$. Componentwise $U+i_p$ is divisible by $p$, hence equals $p$, determining the tuple
uniquely. For another restricted $T$, compute $E=W_{U,B}(T)\bmod Q$ with $B\equiv1\bmod Q$.
Then $E$ equals $2^{i_p}$ in each component because the binomial polynomials through degree
$U$ have invertible denominators.

\paragraph{Summing the local values.}
We need an operation on a residue $G$ with local values $0\le g_p<2^{4U^2}$. It outputs
$\Sigma(G)=\sum_p g_p$ using a fixed number of integer operations. Put $H=(P^w-1)/2\bmod Q$
with division by the unit 2. Determine $Y$ by
\[
 YP^k\equiv GH^w M^k\bmod Q,\qquad 0\le Y<M^k.
\]
Modulo $p^k$ this forces $Y\equiv g_p((p^w-1)/2)^w(M/p)^k$. The sum of these expressions over
the primes has these residues and equals
\[
 M^k 2^{-w}\sum_p g_p(1-p^{-w})^w.
\]
Since there are fewer than $U$ terms and $U2^{4U^2}<2^w$, the displayed sum lies in
$[0,M^k)$. The componentwise congruences uniquely determine it there, so it equals $Y$. Since
$w\sum_p g_pp^{-w}<1$, the ceiling of $2^wY/M^k$ is exactly the desired integer.

\paragraph{Fixing the order.}
Require
\[
 N=\Sigma(1),\qquad \Sigma(E)=2^N-1.
\]
A sum of $N$ binary powers has $N$ ones only in the absence of carries. Thus the labels $i_p$
are precisely $0,\ldots,N-1$ in some order. To make the order unique, set $J=2^{3U}$,
$D=E^{3U}\bmod Q$, $Z=\Sigma(PD)$, and $z_0=Z\bmod J$. Require another restricted residue
$\delta$ as above and
\[
 Z-z_0+2U J^N=J\,\Sigma((P+1+\delta)D).
\]
All local values are less than $2^{4U^2}$ and all digits in base $J$ are smaller than $J$.
Equating digits says the prime at the next position is the current prime plus $1+\delta_p$,
and at the last position use $2U$ as the successor. This forces ascending order and
determines $\delta$ uniquely. That order satisfies the conditions since every gap is at most $U$.

For a nonnegative integer $a<2^s$ the unique idempotent $I\bmod Q$ with $\Sigma(IE)=a$
carries exactly the binary digits of $a$ at the ordered positions, with zero padding. Each
prime-power ring has just the idempotents zero and one. Thus arbitrary fixed Boolean circuits
on entire words can be implemented in parallel componentwise by multiplication and
complement, followed by conversion back by $\Sigma$. A complement on $s$ bits is masked to
$(2^s-1)$. Shifts by prescribed integers are multiplication or Euclidean division by powers
of two, with truncation by remainders. In every operation all residues, quotients and reduced
fractions are determined.

\subsection{The computation tableau}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:counts}]

Take a one-tape machine, with a finite transition list in which different choices have
different labels even when the effects agree. Any fixed polynomial-time verifier on several
tapes can first guess a length-bounded list of bits, require unused bits zero and simulate in
one tape by sweeping blocks encoding the tracks and marked heads. Guessing the padded bits
and sweeping cause only polynomial overhead and preserve counts. Alternatively preserve the
branches on each simulated step and record the transition at the unique head. Pad halting
configurations deterministically to a fixed polynomial time $t=t(\ell(x))$, chosen integral
and at least $\ell(x)+2$.

Use $t+1$ rows of width $L=4t+6$, and $s=(t+1)L$ bits for one symbol mask. At row position
$j$, column $i$, the bit index is $jL+i$. Reserve the first and last columns as fixed
sentinels. Start the head in column $t+2$, and place the input there and to its right, least
significant bit first. A fixed reversal routine is allowed. The initial row is specified by
$x2^{t+2}$, its complement inside the length-$\ell(x)$ input block, blank and sentinel masks
and the marked start position. No path can reach the sentinels within time $t$.

Use one word for each symbol of the finite cell alphabet consisting of tape symbols with
optional head state, and one word for each outgoing transition, including a null label at
non-head cells and throughout the final row. Require these two families separately to be
disjoint and cover all $s$ positions. All such mask operations are available by
Section~\ref{sec:bits}. Column zero is $(2^{(t+1)L}-1)/(2^L-1)$, and the last column is its
shift by $L-1$. Row zero is $2^L-1$ and the final row its shift by $tL$. Thus every mask used
here has a fixed formula.

Forbid a non-null transition elsewhere than an appropriate head and forbid a null transition
at any head outside the final row. At each interior nonfinal site the symbols and transitions
of the left, central and right cells determine the successor symbol uniquely whenever there
is a legal single head. For every forbidden tuple of these six labels and the next central
symbol, intersect their seven words shifted by $+1,0,-1,-L$ as appropriate with the interior
nonfinal mask, and require zero. This is a fixed finite list independent of $x$. The
sentinels are enforced in every row. Starting from a single head the local rule inductively
gives exactly the legal global successor with a single head. Require a head with accepting
state in the last row using nonempty intersection. This gives a bijection between accepting
paths and legal mask data, including deterministic padding.

The chosen values $t,L,s,U$ are polynomial in the input bit length. Each power in the
preceding calculations has polynomial exponent value and base bit length, and the fixed
number of compositions preserves polynomial bit length. Every auxiliary once the masks are
fixed is unique apart from the choices of points in the $j$ applications of
\eqref{eq:crossing}. Every correct path is admitted by all choices of the bound for all
sufficiently large $x$, since the required bit lengths admit one common polynomial bound
before $j$ is chosen. The converse implications for powers, binomial data, the CRT labels and
the tableau use the same bound $W$ and leave no possible very large solutions. Splitting
fixed polynomials into addition and multiplication gates adds only determined intermediates
of polynomial bit length. Equality means two weak inequalities and a strict integer
inequality is shifted by one. The total multiplicity is therefore $\gamma=b_0^j$, including
the new coordinates.

For clarity, impose the bounds by $W$ on the subsequent tests only. The signed-coordinate
calculations defining the points in \eqref{eq:crossing} can exceed $W$, but all their bit
lengths are polynomial in the input length. Consequently an external bound whose bit length
eventually dominates that polynomial retains the entire count.
\end{proof}

\section{The repeated Pell solutions}\label{sec:pell}

We now specify one finite system of quadratic inequalities. For Theorem~\ref{thm:jets} use
$C_{w,n}$ from Proposition~\ref{prop:family}. For the single-row construction one can instead take
\begin{equation}\label{eq:single}
                      C_{w,n}=\1_{\{w=1\}}c_{1,n}
\end{equation}
from Proposition~\ref{prop:rows}. All the subsequent counting and geometric steps work for
either machine, with its own parameters. The parameters $D,R,(d_i)$ of the machine are
encoded as a single positive integer. At first leave its value and a lower cutoff $n_0$
unspecified. Apply Proposition~\ref{prop:counts} to the machine whose input is the polynomial
pairing of this code with $w,n$. Include the pairing equation, the code equation and the
conditions
\[
 1\le w\le n,\qquad n\ge n_0,\qquad
              a_w=w+2,\qquad b_w=w+1.
\]
Here $a_w,b_w$ also name coordinates of the system. Write $\gamma$ for the constant
multiplicity in Proposition~\ref{prop:counts}.

\subsection{A progression of indices}

Recall $A_j+\sqrt8\,U_j=\lambda^j$ from Section~\ref{sec:rows}. The positive solutions of
$A^2-8U^2=1$ are exactly $(A_j,U_j)$ for $j\ge1$. Indeed the smallest unit greater than one
with positive abscissa and nonnegative second coordinate is $\lambda$, since $U\ge1$ forces
$A\ge3$. Divide by successive powers of $\lambda$ to reduce to the interval $[1,\lambda)$.

Select the pair $A_k,U_k$ by $A_k\le n<3A_k+8U_k$. Compute $A_a,U_a$ by taking the fourth
power of $A_k+\sqrt8\,U_k$, so $a=4k$. Set $B_n=A_a-1$ as in \eqref{eq:weight}. Impose in addition
\begin{equation}\label{eq:pell}
 \begin{gathered}
 X^2-8Z^2=1,\qquad X>1,\quad Z>0,\\
 Z=U_a Y,\qquad Y=n+B_n T_0,\qquad T_0\ge0 .
 \end{gathered}
\end{equation}
Here $X$ denotes an integer coordinate. The index $k$ is used only in describing the
solution, so the inequalities require no variable-index powering.

\begin{lem}\label{lem:repeats}
For fixed $w,n$ the possible $X$ are precisely
\begin{equation}\label{eq:positions}
              X=A_j,\qquad j=a(n+vB_n),\qquad v=0,1,2,\ldots .
\end{equation}
At each such position the Pell coordinates are unique.
\end{lem}
\begin{proof}
For $j=ta+r$, $0\le r<a$, the binomial expansion gives
$U_j\equiv A_a^tU_r\bmod U_a$. As $\gcd(A_a,U_a)=1$ and $0\le U_r<U_a$, one has $U_a\mid U_j$
precisely for $a\mid j$. Now $U_{ta}/U_a$ as a function of $t$ satisfies the recurrence with
trace $2A_a$ and initial values $0,1$. Modulo $B_n$ this gives $U_{ta}/U_a\equiv t$. The
recurrence also gives $U_{ta}/U_a\ge t$ for $t\ge1$. Since $0<n<B_n$, the condition on $Y$ is
exactly $t=n+vB_n$ for $v\ge0$, and $T_0$ is determined.
\end{proof}

\subsection{Fixing the parameters}

Split polynomial expressions into deterministic addition and multiplication gates, use two
inequalities per equality and shift strict inequalities by one. Keep the three equations of
\eqref{eq:pell} in their displayed quadratic form. Bound the absolute value of every
coordinate by $X$. This adds two linear inequalities per coordinate and requires no new
variables. Let $l$ be the number of integer coordinates, $H$ the total number of
inequalities, and $\mathcal Q$ the list of left sides, each required to be nonnegative.

Choose the parameters by
\begin{equation}\label{eq:parameters}
 \begin{aligned}
 D&=100(l+2),& M&=3l+2DH+Dl+D,\\
 R&=2M+4D+3,& b&=2D+1,\\
 d_i&=(-1)^i\binom bi
        \frac{\mathrm B(R+i,b+1)}{\mathrm B(R,b+1)}
         &&(0\le i\le b).
 \end{aligned}
\end{equation}
Here $\mathrm B(s,t)=\int_0^1 u^{s-1}(1-u)^{t-1}\,du$. The ratios are rational and $d_0=1$.
These choices determine the single code. Both the code and $n_0$ enter as numerical constants
in fixed slots. The size of the system was determined using the fixed machine with the code
as an input, so neither value changes $l$ or $H$.

For fixed code, the paired input has bit length $O(\log n)$ when $1\le w\le n$. The first $X$
in \eqref{eq:positions} already has bit length comparable to $n\log n$. Choose $n_0$
sufficiently large that Proposition~\ref{prop:counts} applies and every one of its solutions,
including the pairing calculation, fits within the first bound. The fourth-power calculations
are polynomially bounded in $n$, and $Z,Y,T_0\le X$. Thus at every position in
\eqref{eq:positions} the number of solutions for fixed $w,n$ is exactly
\begin{equation}\label{eq:exact}
                              \gamma C_{w,n}.
\end{equation}
By Lemma~\ref{lem:repeats} a larger admissible $X$ changes only the Pell coordinates. This
uses the total count in Proposition~\ref{prop:counts}.

For either machine put
\[
 I_*(p)=\sum_{n\ge n_0}\sum_{w=1}^{n}
                  b_w^D C_{w,n} W_n T(p,c_w).
\]
For the machine of Proposition~\ref{prop:family}, since $w\le n$, the difference $I-I_*$ is a
finite sum of rational functions in $p$ over $K_0$ regular on $\Omega$. For every tuple in
\eqref{eq:jets} the derivatives of this difference lie in the field generated by the
arguments over $K$. Thus in this case $I_*$ satisfies the same inequality.

\section{An integral giving the specified coefficients}\label{sec:integral}

Write $r_+=\max(r,0)$. For rational $\alpha<\beta$ choose distinct rational nodes
$s_0,\ldots,s_D$ in $[\alpha,\beta]$. For $z>0$ define
\begin{equation}\label{eq:cutoff}
       C_{\alpha,\beta}(u,z)
       =\sum_{j=0}^D \frac{(u-s_j z)_+^D}
                             {\prod_{h\ne j}(s_h-s_j)} .
\end{equation}
It vanishes for $u\le\alpha z$ and equals $z^D$ for $u\ge\beta z$,
by the leading coefficient in Lagrange interpolation of $(u-sz)^D$
in $s$. At $u\ge\beta z$ the two occurrences of $(-1)^D$ cancel.
For the interval $[-1,-1/2]$ use negatives of rational squares
as nodes. All these expressions are $C^{D-1}$ in their arguments.

Take $0<x\le1/4$ and $-1\le y_i\le1$. Define
\begin{equation}\label{eq:indicator}
   F(x,y)=\prod_{Q\in\mathcal Q} C_{-1,0}\bigl(x^2 Q(y/x),x^2\bigr)
             \prod_{i=1}^l C_{-1,-1/2}(-y_i^2,x).
\end{equation}
All arguments $x^2 Q(y/x)$ extend polynomially to $x=0$.
At $y=xw$ the first product tests the integer inequalities
exactly. The second product requires $y_i^2<x$ for all $i$ and
equals $x^{Dl}$ when $y_i^2\le x/2$ for all $i$.

Use coordinates $y_i$ indexed by the corresponding integer variables. In particular
$y_X,y_{a_w},y_{b_w}$ denote three of them. Introduce
\[
     u_0=-1/2\le u\le1,\quad 1\le v\le2,\quad
     0\le r,h\le2,\quad 0\le t\le1/4 .
\]
For $0\le p\le1$ put $\Phi_p=(p-u)_+^D$ and define
\begin{equation}\label{eq:test}
 \begin{aligned}
 \phi={}& F(x,y)\,\Phi_p\,(y_{a_w}-v y_{b_w})_+^D
                         (1-r(u+v))_+^D r^{2D+2}\\
        &{}\cdot(t^2-4x)_+^D(1+t^2-h)_+^D(hx-2t y_X)_+^D .
 \end{aligned}
\end{equation}
Our integral is
\begin{equation}\label{eq:signal}
 \mathcal J(p)=\int x^{3l}\sum_{\mathbf q\in\Z^l}
             \phi(x,x\mathbf q,u,v,r,h,t;p)\,dx\,du\,dv\,dr\,dh\,dt .
\end{equation}
For fixed $x>0$ only $O(x^{-l/2})$ samples meet the support. All factors are bounded, giving
absolute convergence.

\begin{prop}\label{prop:match}
There is a positive rational number $\delta$ independent of $p$ with
$\mathcal J(p)=\delta I_*(p)$ for $0\le p\le1$.
\end{prop}
\begin{proof}
At a nonzero sample the first product in \eqref{eq:indicator} imposes $Q(\mathbf q)\ge0$ for
every $Q\in\mathcal Q$. The last three factors of \eqref{eq:test} require
\[
             2tX<h<1+t^2,\qquad 0<x<t^2/4.
\]
Since $t\le1/4$, the first pair of inequalities has a solution precisely for $0\le
t<(X+\sqrt{X^2-1})^{-1}$, and this upper bound is less than $1/4$ for our large $X$. In this
range $x q_i^2\le x X^2<1/4$ for every coordinate. Consequently $x\mathbf q$ lies in the
original box and $F(x,x\mathbf q)=x^{2DH+Dl}$ throughout the integration region.

Integrating in $r$ yields
$\mathrm B(2D+3,D+1)(u+v)^{-2D-3}$, since $1/(u+v)\le2$. The integrations in $u,v$ then yield
$x^D b_w^D T(p,c_w)$, apart from this beta factor, by \eqref{eq:kernel}. Integration in $h$
contributes
\[
             \mathrm B(D+1,D+1)x^D(1+t^2-2Xt)^b .
\]
With $M$ as in \eqref{eq:parameters}, the remaining $x$-integral is
\[
        \int_0^{t^2/4}x^{M+D}(t^2-4x)^D\,dx
       =4^{-M-D-1}\mathrm B(M+D+1,D+1)t^{R-1}.
\]
For $X=A_j$, the last endpoint for $t$ equals $\lambda^{-j}$. Substitution $t=\lambda^{-j}z$ gives
\begin{align*}
 \int_0^{\lambda^{-j}} t^{R-1}(1+t^2-2A_jt)^b\,dt
 &=\lambda^{-Rj}\int_0^1 z^{R-1}(1-z)^b(1-\lambda^{-2j}z)^b\,dz\\
 &=\mathrm B(R,b+1)\sum_{i=0}^b d_i\lambda^{-(R+2i)j}.
\end{align*}
Summing over every $j$ in \eqref{eq:positions} gives exactly $\mathrm B(R,b+1)W_n$. The
remaining factor \eqref{eq:exact} accounts for all witnesses. Thus $\delta$ is $\gamma$ times
the four beta factors and $4^{-M-D-1}$. All are positive rational numbers.
\end{proof}

\section{Lattice sampling on a rational elliptic surface}\label{sec:surface}

\subsection{Sections of the elliptic fibration}

Take a general pencil of plane cubics through eight rational points
with nine distinct transverse base points and geometrically integral
members. Such data exist over $\Q$. A general line in $\PP^9$ misses
the reducible cubics, a closed locus of dimension at most $2+5=7$.
Two general generators meet transversely. Any eight of the nine
intersections impose independent conditions. Indeed, restriction
to a smooth cubic in the pencil leaves a line bundle of degree one
after subtracting the eight points, with one section, and the kernel
of restriction has dimension one. The required properties therefore
hold on a nonempty open set of ordered eight-tuples, which contains
rational points. The ninth base point is rational as well.

Blow up the nine points to obtain a rational surface $T$.
Denote by $F=-K_T$ the fiber class, by $O$ the ninth exceptional
section and by $v$ the difference of the first two exceptional
curves. Then
\[
          O^2=-1,\qquad O\cdot F=1,\qquad F^2=0,\qquad
                      v^2=-2,\qquad v\perp O,F .
\]

\begin{lem}
Every class $C_k=O+kv+k^2F$ for $k\in\Z$ is represented by a
section of the elliptic fibration. Consecutive sections are disjoint.
\end{lem}
\begin{proof}
The class has square $-1$, fiber degree one and Euler characteristic
one by Riemann--Roch. Serre duality gives $h^2=0$ since
$(K_T-C_k)\cdot F=-1$. An effective representative has one horizontal
component of degree one. Its normalization maps isomorphically to
the base, so its image is a section, of square $-1$ by adjunction.
As every fiber is integral, the vertical remainder has class a
nonnegative multiple of $F$. The square forces this multiple to be
zero. Finally $C_k\cdot C_{k+1}=0$. We may compute all section
dimensions after extension to $\C$.
\end{proof}

For $x>0$ and real $y,z$ put
\begin{equation}\label{eq:slope}
 \begin{aligned}
     k&=\lfloor y/x\rfloor,\qquad b=y-kx,\qquad a=x-b,\\
     h&=z-k^2a-(k+1)^2 b .
 \end{aligned}
\end{equation}
Define $V$ to be zero at $x\le0$ and set
\begin{equation}\label{eq:V}
                  V(x,y,z)=2h_+^2-(h-a)_+^2-(h-b)_+^2
                                   \qquad(x>0).
\end{equation}

\begin{prop}\label{pr:uniform}
The function $V$ is continuous and homogeneous of degree two.
For integral triples in the $m$th dilation of any fixed bounded box,
\begin{equation}\label{eq:surface}
          h^0(T,xO+yv+zF)=\tfrac12 V(x,y,z)+O(m+1)
\end{equation}
uniformly, including where the slopes $k$ are unbounded.
\end{prop}
\begin{proof}
For $x>0$ the divisor is linearly equivalent to $aC_k+bC_{k+1}+hF$.
The divisor $C_k+C_{k+1}+F$ is nef by intersection with its
components and every other irreducible curve. It pairs with our
class to $2h$. Thus $h<0$ rules out effectivity. For $h\ge0$,
negative intersections force at least $(a-h)_+$ copies of $C_k$
and $(b-h)_+$ copies of $C_{k+1}$ in every effective representative.

Put $\alpha=\min(a,h)$ and $\beta=\min(b,h)$. Removing these fixed
components leaves $P=\alpha C_k+\beta C_{k+1}+hF$. We have
\begin{equation}\label{eq:nef}
 P^2=2h(\alpha+\beta)-\alpha^2-\beta^2,\qquad
 h^0(P)=1+\tfrac12(P^2+\alpha+\beta).
\end{equation}
For $h=0$ this is immediate. Otherwise at least one coefficient
is positive. For the first section $C$ added to $hF$, restriction
to a smooth fiber gives a degree-one line bundle whose unique
section up to scale vanishes at its intersection with $C$. Hence
$C$ is fixed and $h^0(C+hF)=h+1$. Riemann--Roch and duality give
$H^1(C+hF)=0$. Add the remaining copies successively. The restriction
after adding the $j$th copy of a section has degree $h-j\ge0$ on
it, since the two sections are disjoint. The restriction sequence
preserves vanishing of $H^1$, proving \eqref{eq:nef}.

Here $P^2=V(x,y,z)$, so the error for $x>0$ is at most $1+x/2$.
For $x<0$ the fiber degree excludes sections. For $x=0$ effectivity
requires a sum of fibers, hence $y=0$ and $z\ge0$, giving $z+1$
sections. The formulas agree across integral slopes, and the bound
$0\le V\le2xz_+$ for $x>0$ gives continuity at $x=0$.
Homogeneity follows from \eqref{eq:slope}.
\end{proof}

\subsection{The fourth derivative}

Fix $0<x\le1/4$ and set $J_x(y)=\int_0^{10} V(x,y,z)\,dz$. Put
\[
             q=k^2a+(k+1)^2b=\frac{y^2+ab}{x},\qquad H=10-q.
\]
For $|y|<3\sqrt{x}$ we have $q\ge0$ and
$q+\max(a,b)\le y^2/x+5x/4<10$. Integrating \eqref{eq:V} gives
\begin{equation}\label{eq:cubic}
              J_x(y)=P_k(y)=\frac{2H^3-(H-a)^3-(H-b)^3}{3}.
\end{equation}
For fixed $k,x$ this is a cubic polynomial in $y$. Direct expansion
gives
\begin{equation}\label{eq:jump}
            P_k-P_{k-1}=4(y-kx)^3,\qquad P_k'''=12(2k+1).
\end{equation}
Indeed, with $b=y-kx$ the previous pair of coefficients is
$-b,x+b$, and the previous value of $H$ is $H+2b$.

\begin{lem}[Sampling]\label{lem:sample}
For $l\ge1$ and any $C^{4l}$ function $f$ supported in
$\{|y_i|\le\sqrt x:1\le i\le l\}$,
\begin{equation}
  \int_{[-1,1]^l\times[0,10]^l}
      \left(\prod_{i=1}^l\partial_{y_i}^4\right) f(y)
        \prod_{i=1}^l V(x,y_i,z_i)\,dy\,dz
                  =24^l\sum_{w\in\Z^l}f(xw).
\end{equation}
\end{lem}
\begin{proof}
By \eqref{eq:jump}, the first two derivatives and the value in \eqref{eq:cubic} agree
at each knot. The third derivative jumps by $24$. The distributional
fourth derivative on $|y|<3\sqrt x$ is therefore
$24\sum_k\delta_{kx}$ restricted to this interval. Integrate by parts
in each coordinate successively. For fixed $x$ there are only
finitely many knots meeting the support. We never differentiate in $x$.
\end{proof}

\section{Averaging the cubic and recovering its samples}

To turn \eqref{eq:signal} into one volume we shall need two
different integrals against the same geometric factors. A signed
polynomial must retain the lattice samples. The individual first
and second moments of its inputs must be computable in $\Q[p]$.

Introduce three shifts $s_{ij}\in[0,x]$ for each $i$ and set
$Y_i=y_i+\sum_{j=1}^3s_{ij}$. On $|y_i|\le\sqrt x$ we have
$|Y_i|\le(1+3\sqrt x)\sqrt x<3\sqrt x$. Thus we remain in the
range of \eqref{eq:cubic}. With $r$ the fractional part of $Y/x$
and $Z_0=10$, expansion gives
\begin{equation}\label{eq:average}
 \begin{aligned}
 J_x(Y)={}& Z_0^2x-Z_0x^2-2Z_0Y^2+xY^2+Y^4/x\\
          &{}+x^3\left(\tfrac13-r^2(1-r)^2\right).
 \end{aligned}
\end{equation}
Integration in one free shift covers a whole period of the last
parenthesis, whose mean is $3/10$. The interval has length $x$,
so integration of $Y^4/x$ also gives a polynomial. Hence one free
shift makes the integral of $J_x(Y)$ a rational polynomial in
$x,y$ and the remaining shifts.

For the signed expression we use a different identity. If $f$
is compactly supported within the working interval, then
\begin{equation}\label{eq:endpoint}
 \int_0^x\!\!\int J_x(y+s)\bigl(f(y)-(s-x)f'(y)\bigr)\,dy\,ds
                       =x\int J_x(y)f(y)\,dy .
\end{equation}
After integration by parts in $y$ the multiplier of $f$ is
$\partial_s((s-x)J_x(y+s))$. The endpoint at $s=x$ vanishes,
and the other gives the right side. The argument holds with
the other shifts fixed. Define
\[
      \Psi=\left(\prod_{i=1}^l\prod_{j=1}^3
                   (1-(s_{ij}-x)\partial_{y_i})\right)
                 \left(\prod_{i=1}^l\partial_{y_i}^4\right)\phi .
\]
All operators act on the same test function and $D>7l$.
Their outputs are supported in $|y_i|\le\sqrt x$. Applying
\eqref{eq:endpoint} once per shift and then Lemma~\ref{lem:sample}
gives
\begin{equation}\label{eq:recovery}
          \int \Psi\prod_{i=1}^l V(x,Y_i,z_i)=24^l \mathcal J(p).
\end{equation}
The integral is over the previous ranges and the additional
intervals $0\le z_i\le10$ and $0\le s_{ij}\le x$, with Lebesgue
measure in all variables. Their closure is a fixed rational
polytope. The factor $x^{3l}$ in \eqref{eq:signal} comes precisely
from \eqref{eq:endpoint}. Boundedness of the differentiated factors
on this compact domain justifies integration down to $x=0$.

\section{Separating the low moments}

We put \eqref{eq:recovery} into a form suitable for constructing
a polytope. All affine functions and polytopes in this section
are rational. A geometric weight is a product, with repetitions,
of functions $V$ of affine arguments and factors
$(a-\ell^2)_+$ with $a,\ell$ affine. The arguments may involve
$p$. In particular an affine positive part is allowed by taking
$\ell=0$.

\begin{prop}\label{pr:normal}
There are a fixed full-dimensional rational polytope $B$, a geometric
weight $W(\xi,p)$ on $B$, a list $\mathbf z(\xi)$ of affine or
concave piecewise affine functions, and a polynomial $P$ over $\Q$
such that
\begin{equation}\label{eq:normal}
                 \int_B W(\xi,p)P(\mathbf z(\xi))\,d\xi
                          =Q_0(p)\mathcal J(p).
\end{equation}
Here $Q_0\in\Q[p]$ is positive on $[0,1]$. The mass of $W$ is
positive on this interval, and each of
\[
                    \int_B W,\qquad \int_B W z_i,\qquad
                    \int_B W z_i^2
\]
belongs to $\Q[p]$. Only $W$ depends on $p$ on the left of
\eqref{eq:normal}.
\end{prop}

\subsection{Reducing quadratic positive parts}

Expand the differentiated product of \eqref{eq:recovery}, leaving
$\Phi_p$ untouched. In each summand there is, for every $i$, a
factor $(c_i x-y_i^2)_+^{a_i}$ with $c_i$ a positive rational
square at most one and $a_i\ge D-7l$, by the choice of nodes in
\eqref{eq:cutoff}. Set these support factors aside. The remaining
positive parts, apart from $\Phi_p$ and $V$, are powers of rational
quadratics or affine functions independent of $p$, the shifts and
the surface heights $z_i$ in \eqref{eq:recovery}. Their exponents
are at least $D-7l$. The ordinary polynomial multiplier may involve
the shifts but contains no surface heights.

Write each remaining quadratic as $g=L+\sum_{\nu=1}^r q_\nu$,
where $L$ is affine and $q_\nu$ is a nonzero rational multiple of
a rational linear form squared. Diagonalization over $\Q$ gives
$r\le l+6$ since only $x,y,u,v,r,h,t$ occur. For $a\ge D-7l$
put $h=a-2r\ge3$. Then
\begin{equation}\label{eq:simplex}
        g_+^a=\frac{a!}{h!}
         \int\left(L+\sum_{\nu=1}^r t_\nu\right)_+^h
                     \prod_{\nu=1}^r(q_\nu-t_\nu)_+\,d\mathbf t .
\end{equation}
Indeed $w_\nu=q_\nu-t_\nu$ reduces the integral for $g>0$ to
the simplex $\sum_\nu w_\nu\le g$, $w_\nu\ge0$, with integrand
$(g-\sum_\nu w_\nu)^h\prod_\nu w_\nu$.
The integral is zero for $g\le0$. Use a fresh box for each
occurrence, with rational endpoints strictly enclosing the ranges
of all $q_\nu$ and the full possible support. Such bounds exist
since the original domain and the simplex budgets are bounded.

When the coefficient of the square in $q_\nu$ is positive use
\[
       (q_\nu-t_\nu)_+=(q_\nu-t_\nu)+(t_\nu-q_\nu)_+.
\]
For a negative coefficient leave the original factor unchanged.
Expand on the fixed box just chosen. After division by a positive
rational each retained positive part is affine minus a square,
taken to its positive part. Its threshold $t_\nu=q_\nu$ lies in
the interior of its own interval. Integrating this factor against
any polynomial in $t_\nu$ therefore gives a polynomial in the
original variables. The other term from the displayed identity
is already polynomial. In particular no square involves a shift.

\subsection{Splitting affine positive parts}

For each remaining affine factor $L_+^h$ with $h\ge3$ introduce
a fresh variable $r\in[-B',B']$, where the rational number $B'$
strictly exceeds the maximum of $|L|$ on its box. We have
\begin{equation}\label{eq:hinge}
                L_+^h=h(h-1)\int_{-B'}^{B'}
                                (L-r)_+^{h-2}r_+\,dr .
\end{equation}
For $L>0$ the integration is over $0<r<L$ and otherwise the
integrand vanishes. Regard the two bases of the powers as the
negatives of two separate concave piecewise affine functions
\[
                    z_1=\min(0,r-L),\qquad z_2=\min(0,-r).
\]
For $j=1,2$ their individual moments are
\begin{equation}\label{eq:separate}
 \int_{-B'}^{B'} z_1^j\,dr=\frac{(-1)^j(L+B')^{j+1}}{j+1},
 \qquad
 \int_{-B'}^{B'} z_2^j\,dr=\frac{(-1)^j(B')^{j+1}}{j+1}.
\end{equation}
The joint product in \eqref{eq:hinge} retains the cutoff although
each of these separate integrals is polynomial.

Using a finite index $\sigma$ for the expanded summands, we obtain
\begin{equation}
         24^l \mathcal J(p)=\sum_\sigma\int_{B_\sigma}
                   W_\sigma(\xi,p)P_\sigma(\mathbf z(\xi))\,d\xi .
\end{equation}
The polytopes $B_\sigma$ consist of the original intervals, including
$0\le s_{ij}\le x$ and $0\le z_i\le10$, and the boxes and intervals
of \eqref{eq:simplex}--\eqref{eq:hinge}. In $\mathbf z$ include the
ordinary coordinates occurring in the polynomial multipliers and
the two concave functions from each occurrence of \eqref{eq:hinge}.
Use individual coordinates for the shifts. The surface heights
$z_i$ in the arguments of $V$ are \emph{excluded} from this list.
The weights consist of the shifted surface factors, the support
factors, $\Phi_p$, and the retained oriented square factors of
\eqref{eq:simplex}. All scalar coefficients can be absorbed into
$P_\sigma$. Only the weights involve $p$.

\subsection{Computing the separate moments}

\begin{lem}\label{lem:moments}
For every $\sigma$, the mass $c_\sigma(p)=\int_{B_\sigma}W_\sigma$
is in $\Q[p]$ and positive on $[0,1]$. The corresponding
integrals against any one input to $P_\sigma$, or its square,
are rational polynomials in $p$.
\end{lem}
\begin{proof}
For an individual concave input integrate its extra variable
using \eqref{eq:separate}. The affine arguments there involve
neither shifts nor surface heights. Integrate all coordinates
introduced in \eqref{eq:simplex}. Each remaining positive part
in these coordinates has its own integration interval and an
interior polynomial threshold. These integrations consequently
leave rational polynomial multipliers.

For $0\le p\le1$, the factor $\Phi_p$ restricts $u$ to
$[-1/2,p]$ with integrand factor $(p-u)^D$. Integrating the
polynomial multipliers there and over the fixed intervals in
$v,r,h,t$ leaves a polynomial over $\Q$ in $p,x,y$ and any
individual shift under consideration. At this stage no multiplier
contains a surface height. The only possible dependence of a
multiplier on the shifts is through one individual shift or its
square when that coordinate is the chosen input.

Integrating the surface heights gives $J_x(Y_i)$ for each $i$.
In every triple of shifts at least one shift is absent from the
multiplier. Integrate it first using \eqref{eq:average}. This
leaves a polynomial, and so does integration of the other shifts
on $[0,x]$. The formula applies on the whole required range
because $y_i^2\le c_i x\le x$ on the support.

The remaining $y_i$ integrations have endpoints
$\pm\sqrt{c_i x}$ and polynomial integrands there. Since each
$\sqrt{c_i}$ is rational, only nonnegative integral powers of
$\sqrt x$ occur, with coefficients in $\Q[p]$. Each such power
has rational integral on $[0,1/4]$. This proves the assertions
on moments.

For positivity of the mass choose $x$ small and positive,
$y_i$ near zero, shifts in the interiors of their intervals,
surface heights near nine and $-1/2<u<p$.
Every retained square factor has its own interval crossing its
threshold. The functions from \eqref{eq:hinge} occur only in the
polynomial. These choices make $W_\sigma$ positive on an open
set for every $p$, including the two endpoints.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:normal}]
Use independent copies of all $B_\sigma$ and the product of their
weights. Multiplying $P_\sigma$ by $c_\sigma(p)$ before summation
would give $24^l \mathcal J(p)\prod_\sigma c_\sigma(p)$ on integration.
To make those polynomial coefficients independent of $p$, put
$d_0=\max_\sigma\deg c_\sigma$ and add coordinates
$v_1,\ldots,v_{d_0}\in[-1,1]$ with product weight
\[
                             \prod_{i=1}^{d_0}(2+v_i+p).
\]
For one coordinate integration of $1$ gives $4+2p$ and integration
of $v_i$ gives $2/3$. Thus integration of square-free monomials
produces all the polynomials $(4+2p)^j(2/3)^{d_0-j}$,
$0\le j\le d_0$. They span $\Q[p]_{\le d_0}$. Choose rational
polynomials $L_\sigma(v)$ integrating to $c_\sigma(p)$ in this
weight. When $d_0=0$ use constants.

Take $B$ to be the product domain, $W$ the full product weight,
and $P=\sum_\sigma L_\sigma P_\sigma$. This gives
\eqref{eq:normal} with $Q_0=24^l\prod_\sigma c_\sigma$.
The new factors are nonnegative affine functions on their domain.
Include the new coordinates as individual inputs. Their moments
and the earlier ones have the required property by product
integration and Lemma~\ref{lem:moments}.
\end{proof}

\section{One polytope for the entire family}\label{sec:polytope}

\begin{lem}\label{lem:concave}
Let $P$ be any rational polynomial on a compact rational box in
$\R^a$. There are a product $\Delta$ of ordered simplices with
uniform probability measure, a rational concave piecewise affine
function $H(\mathbf z,r)$ on the product of the box and $\Delta$,
and positive rational constants $C_0,L_0,R_1$ such that
\begin{equation}\label{eq:expect}
             \mathbb E_r H(\mathbf z,r)=P(\mathbf z)+
                       C_0+L_0\sum_i z_i-R_1\sum_i z_i^2.
\end{equation}
Each affine piece in a minimum representation of $H$ is
nondecreasing in each $z_i$. Both $H$ and the last three terms
together on the right are at least one.
\end{lem}
\begin{proof}
By polarization of monomials, $P$ is a sum of univariate rational
polynomials $h_j(d_j\cdot\mathbf z)$ in rational directions.
For each direction choose a rational interval containing its
range in the interior and a rational $\kappa_j>0$ so large that
$h_j(t)-\kappa_jt^2$ has strictly negative second derivative on
the interval. Choose an integer $R_1>0$ making
\[
                      R_1\mathrm{Id}-\sum_j\kappa_jd_jd_j^t
\]
positive definite. Rational symmetric elimination decomposes this
matrix into a sum of $b_i w_iw_i^t$ with positive rational $b_i$
and rational vectors $w_i$. Append the functions $-b_i t^2$ in
these directions. We have now written
\[
                  P(\mathbf z)-R_1\sum_i z_i^2
                              =\sum_j q_j(d_j\cdot\mathbf z)
\]
with $q_j''<0$ on the chosen intervals. The diagonal correction
uses only the separate moments of Proposition~\ref{pr:normal}.

Consider one $q$ on $[A,B']$ and set $L=B'-A$. Twice integrating
the second derivative gives
\[
 q(t)=q(A)+q'(B')(t-A)
              +\int_A^{B'}\min(t-A,u-A)(-q''(u))\,du .
\]
Represent $-q''(A+Ls)$ in the degree-$n$ Bernstein basis with
positive rational coefficients $\beta_j$. To see this, the degree-$n$
coefficients of $s^k$ are $\binom jk/\binom nk$, converging uniformly
in $j$ to $(j/n)^k$ for fixed $k$. Strict positivity on the compact
interval gives the desired representation for large $n$.

Under uniform probability on the ordered simplex
$0\le r_1\le\cdots\le r_{n+1}\le1$, the density of $r_{j+1}$
is $(n+1)\binom nj s^j(1-s)^{n-j}$ by slicing. Therefore
\begin{equation}\label{eq:bern}
  q(A)+q'(B')(t-A)+\frac{L}{n+1}
                  \sum_{j=0}^{n}\beta_j\min(t-A,Lr_{j+1})
\end{equation}
has expectation exactly $q(t)$. It is jointly concave and
piecewise affine in $t,r$ with rational pieces.

Take independent simplices for the different summands. Their
sum of functions \eqref{eq:bern} is a minimum of finitely many
rational affine functions of $\mathbf z,r$. Add $L_0\sum_i z_i$
with $L_0$ large enough that every affine piece has nonnegative
slope in every $z_i$. Add $C_0$ large enough for the two lower
bounds on the compact domains. This proves \eqref{eq:expect}.
\end{proof}

Apply the lemma on a rational box containing the ranges of all
the inputs in \eqref{eq:normal}. Substitution of $\mathbf z(\xi)$
preserves concavity and piecewise affinity. Indeed every affine
piece becomes a nonnegative linear combination of the concave
inputs plus an affine function of $r$, and taking the minimum
preserves concavity. Let $\nu>0$ be the rational Euclidean volume
of $\Delta$. Thus
\[
       \Pi=\{(\xi,r,h):\xi\in B,\ r\in\Delta,\quad
                           0\le h\le H(\mathbf z(\xi),r)/\nu\}
\]
is a fixed full-dimensional rational polytope independent of $p$.
Extend $W$ to it by ignoring the new variables. Integration first
in $h$ and then in $r$ gives
\begin{equation}\label{eq:polytope}
                \int_\Pi W(\xi,p)\,d\xi\,dr\,dh
                         =R_0(p)+Q_0(p)\mathcal J(p).
\end{equation}
Here $R_0$ is the integral against $W$ on $B$ of
$C_0+L_0\sum_i z_i-R_1\sum_i z_i^2$. By
Proposition~\ref{pr:normal} it belongs to $\Q[p]$ and is strictly
positive on $[0,1]$. The absence of mixed quadratic terms in the
correction is what makes this deduction possible.

\section{Geometric realization of the weight}\label{sec:geometry}

We now use $\xi$ for the entire coordinate on $\Pi$, including
the new variables, and write $d=\dim\Pi$. The surface $T$ realizes
each factor $V$ by Proposition~\ref{pr:uniform}. To realize a
factor $(a-\ell^2)_+$, we require a second rational surface.

\subsection{A rational quotient of an elliptic product}

Let $E:y^2=x^3-x$ over $\Q$, with origin $O_E$ at infinity.
Assign line bundles $L(M)$ additively to symmetric integral
two-by-two matrices $M$ on $E^2$. For the diagonal basis use the
pullbacks of $O_E$ by the coordinate projections. For the
off-diagonal basis use the pullback of $O_E$ by addition minus
the two coordinate divisors. With the area form on $E(\C)$
normalized to have integral one, the invariant forms of these
three classes have the three indicated Hermitian matrices. Thus
\[
             c_1(L(M))^2/2=\det M,\qquad
                    \deg(w^*L(M))=w^t M w
\]
for an integral column $w$ defining a homomorphism $E\to E^2$.

For $M$ positive definite, ampleness, Kodaira vanishing and
Riemann--Roch give $h^0(L(M))=\det M$. If $M$ has a negative
direction, choose an integral vector $w$ with $w^t M w<0$.
A translate of its image avoiding containment in a putative
effective divisor contradicts the negative degree. For singular
positive semidefinite $M$, multiplication by a nonzero section of
$L(\mathrm{Id})$ gives the upper bound $\det(M+\mathrm{Id})$.

Let $\mu_4$ act diagonally on the two factors by
$(x_i,y_i)\mapsto(\zeta^2 x_i,\zeta y_i)$. Let
$\pi:E^2\to T_0$ be the finite quotient. It is normal and
projective over $\Q$, using the invariant sections of a linearized
product polarization. The invariant functions $t=x_2/x_1$ and
$w=y_2/y_1$ satisfy
\begin{equation}
                         x_1^2=\frac{w^2-t}{w^2-t^3}.
\end{equation}
Adjoining $x_1,y_1$ recovers the entire function field in degree
at most four. After extension to $\C$ the four automorphisms
fixing $t,w$ give the reverse bound. Thus $t,w$ generate the
invariant field over $\Q$ and $T_0$ is $\Q$-rational.

The coordinate and addition divisors above are invariant, and
the action is free away from finitely many points. For each such
divisor $D$ the identity $\pi^*\pi_*D=4D$ holds in codimension one
by summing the four translates. The pushforward is Cartier.
Indeed the line bundle of $D$ is trivial over the semilocal ring
at a finite fiber. Choose a single local equation on a neighborhood
of this fiber and shrink downstairs so the whole inverse image
is contained in that neighborhood. The field norm of the equation
is a local equation for the pushforward by the valuation formula
for norms on normal varieties. This gives line bundles $\bar L(M)$
on $T_0$ with $\pi^*\bar L(M)=L(4M)$.

Let $T_1\to T_0$ be a fixed smooth projective resolution over
$\Q$ \cite{bm} and denote the pullbacks by $L_1(M)$. Normality
and the projection formula preserve their sections.

\begin{lem}
For integral $M$ with entries $O(m)$ one has uniformly
\begin{equation}\label{eq:para}
              h^0(T_1,L_1(M))=4\,\1_{\{M>0\}}\det M+O(m+1),
\end{equation}
where $M>0$ denotes positive definiteness.
\end{lem}
\begin{proof}
The sheaf $\pi_*\OO_{E^2}$ is torsion free of rank four. For a
sufficiently positive very ample divisor $H$ there are injections
\[
                   \OO_{T_0}(-H)^4\hookrightarrow\pi_*\OO_{E^2}
                                    \hookrightarrow\OO_{T_0}(H)^4.
\]
Use generically independent sections of the twisted sheaf and
of its twisted dual. After tensoring by $\bar L(M)$, the section
counts of the two outer terms differ from $4h^0(\bar L(M))$ by
$O(m+1)$. Indeed restrict to a fixed general smooth integral curve
in $|H|$ avoiding the finite singular locus, after base change to
$\C$. The restriction degrees are $O(m+1)$ in absolute value,
so the bounds follow from the divisor restriction sequences.
The middle count is $h^0(E^2,L(4M))$. Its leading term for
positive definite $M$ is $16\det M$, and the singular semidefinite
bound $\det(4M+\mathrm{Id})$ is $O(m+1)$ in that case of rank
at most one. The negative-direction case has no sections.
\end{proof}

\subsection{Products of the two surfaces}

Let $j$ be the number of factors $V$ in $W$ and $b$ the number
of factors $(a-\ell^2)_+$, including repetitions. Take the
$\Q$-rational variety $Y=T^j\times T_1^b$ and form rational affine
divisor data
\begin{equation}\label{eq:data}
                B(\xi,p)=B_0(p)+\sum_{i=1}^d \xi_i B_i
\end{equation}
by exterior products, written additively. Each $V$ uses the
corresponding $xO+yv+zF$ on its own copy of $T$. Each other
factor uses on its own copy of $T_1$ the matrix
\[
              \begin{pmatrix}1&\ell(\xi,p)\\
                              \ell(\xi,p)&a(\xi,p)\end{pmatrix}.
\]
Its determinant is $a-\ell^2$ and positivity is precisely
$a-\ell^2>0$. We use fixed Cartier representatives for the
generators in \eqref{eq:data}. The $B_i$ are independent of $p$,
and $B_0(p)$ is affine in $p$.

For any positive integer $q$ for which $qB(\xi,p)$ is integral
in these generators, the product formula for sections,
\eqref{eq:surface} and \eqref{eq:para} give
\begin{equation}\label{eq:base}
              h^0(Y,qB(\xi,p))=q^{2(j+b)}2^{-j}4^b W(\xi,p)
                                      + O(q^{2(j+b)-1}).
\end{equation}
This estimate is uniform on $\Pi\times[0,1]$. In particular all
summands near the accumulation of slopes are covered.

\section{The complete linear series}\label{sec:finish}

\subsection{A fixed toric bundle}

Choose $c\in\Z_{>0}$ clearing the denominators of the coefficients
of $B_i$ and of both coefficients of $B_0(p)$. Choose $b_0>0$
integral so that $b_0\Pi$ is a lattice polytope with the integer
decomposition property. For completeness, take a lattice dilation
$K_0$ of $\Pi$ and use $dK_0$. A lattice point of $mdK_0$ is a
nonnegative combination of at most $d+1$ vertices with coefficients
summing to $md$. Taking floors leaves a lattice point at integral
level $j'$ with $0\le j'\le d$. Combine it with $d-j'$ whole
vertices and partition the remaining vertices, with multiplicity,
into groups of $d$. This expresses the original point as a sum of
$m$ lattice points of $dK_0$.

Form $X_0=\Proj_Y\Rho$ from the graded algebra
\begin{equation}
     \Rho_m=\bigoplus_{u\in mb_0\Pi\cap\Z^d}
                        \OO_Y\left(c\sum_{i=1}^d u_i B_i\right),
                          \qquad m\ge0 ,
\end{equation}
with multiplication by addition of lattice indices. Over simultaneous
trivializations of the finitely many bundles it is the semigroup
algebra of the cone over $b_0\Pi$. This semigroup is saturated
since it consists of all lattice points of the cone. It is generated
in degree one by the integer decomposition property. Hence $X_0$
is normal, projective and geometrically integral, with invertible
tautological sheaf. On a dense trivializing open the fiber is a
toric variety with a split dense torus of dimension $d$. This
proves $\Q$-rationality of $X_0$.

Let $\pi_0:X_0\to Y$ be the projection and take a smooth projective
resolution $X\to X_0$ over $\Q$ \cite{bm}. Use on $X$ the pullback
of the affine divisor data
\begin{equation}\label{eq:bundle}
              M(p)=\OO_{X_0}(1)+\pi_0^*(cb_0 B_0(p)),
\end{equation}
writing $M(p)=A_0+pB_0'$ on $X$. Both coefficients are integral
Cartier classes defined over $\Q$. They admit Cartier divisor
representatives over $\Q$ by choosing rational sections at the
generic point.

\begin{prop}\label{pr:full}
Put $n=d+2(j+b)=\dim X$. Then for $0\le p\le1$,
\begin{equation}\label{eq:volume}
          \vol_X(M(p))=K_0'\int_\Pi W(\xi,p)\,d\xi,\qquad
          K_0'=n!\,b_0^d(cb_0)^{2(j+b)}2^{-j}4^b .
\end{equation}
\end{prop}
\begin{proof}
First take $p$ rational and $m$ sufficiently divisible. Normality
of $X_0$ and the projection formula preserve sections upon
resolution. Over a finite affine cover of $Y$, generation in
degree one and the high-degree comparison for $\Proj$
\cite[Lemma~30.14.3]{stacks} give the natural isomorphism
$\Rho_m\simeq(\pi_0)_*\OO_{X_0}(m)$ for all large $m$.
These local isomorphisms agree on overlaps. Twisting by the base
bundle therefore gives the \emph{entire} space
\begin{equation}
 H^0(X,mM(p))=
 \bigoplus_{u\in mb_0\Pi\cap\Z^d}
              H^0\!\left(Y,qB\bigl(u/(mb_0),p\bigr)\right),
                          \qquad q=mcb_0 .
\end{equation}

There are $O(m^d)$ lattice points, so the sum of the errors in
\eqref{eq:base} is $O(m^{n-1})$. The leading terms give the
Riemann sum of the continuous weight on the fixed polytope with
mesh $1/(mb_0)$. Multiplying by $n!/m^n$ gives \eqref{eq:volume}.
This computes the limit for rational classes by homogeneous
scaling. Both sides are continuous in $p$, by continuity of volume
\cite[\S2.2.C]{laz} and compactness of the integration domain.
Thus the identity holds throughout the interval.
\end{proof}

\subsection{A single volume outside the period field}\label{sec:single}

For either choice of machine take $A=A_0$ and $B=B_0'$ in \eqref{eq:bundle}. By
Proposition~\ref{pr:full}, \eqref{eq:polytope} and Proposition~\ref{prop:match} we have
\begin{equation}\label{eq:conclude}
 f(p)=\vol_X(A+pB)=R_*(p)+S_*(p) I_*(p),\qquad
 R_*=K_0'R_0,\qquad S_*=K_0'\delta Q_0 .
\end{equation}
Both polynomials are rational and strictly positive on $[0,1]$. The integral of the weight on
$\Pi$ is positive there by Proposition~\ref{pr:normal} and the positive lower bound on the
height in Lemma~\ref{lem:concave}. Thus every class on the segment is big.

\begin{proof}[Direct proof of Theorem~\ref{thm:one}]
Use \eqref{eq:single} and take $p=0$. Then
\[
       I_*(0)=2^D T(0,3/2)
            \left(y_1-\sum_{3\le n<n_0}c_{1,n}W_n\right).
\]
The integral in \eqref{eq:kernel} is strictly positive at $(0,3/2)$, and its Taylor formula
shows that the value is rational. The finite sum belongs to $K_0\subset K$. By
Proposition~\ref{prop:rows}, $y_1$ is transcendental over $K$. Equation~\eqref{eq:conclude}
at zero therefore gives a big integral divisor $L=A$ with volume transcendental over $K$.
\end{proof}

\subsection{Simultaneous values and derivatives}

\begin{proof}[Proof of Theorem~\ref{thm:jets}]
Use the machine of Proposition~\ref{prop:family}. Let $U$ be the connected component of
$\Omega\setminus\{S_*=0\}$ containing the segment. Equation \eqref{eq:conclude} extends $f$
holomorphically to $U$. At each $z\in U$ and for each $j\ge0$,
\[
 f^{(j)}(z)=R_*^{(j)}(z)+S_*(z) I_*^{(j)}(z)
       +\sum_{a<j}\binom ja S_*^{(j-a)}(z) I_*^{(a)}(z).
\]
This triangular change has nonzero diagonal and coefficients in $K(z)$. After the arguments
are adjoined, the fields generated by the respective lists of derivatives of $f$ and $I_*$
coincide. By Section~\ref{sec:pell} the same holds for $I_*$ and $I$.
Proposition~\ref{prop:family} now proves \eqref{eq:jets}.
\end{proof}

In particular, at the single rational argument $1/3$ we obtain
\[
 \vol_X(3A+B)=3^{\dim X}\bigl(R_*(1/3)+S_*(1/3)I_*(1/3)\bigr).
\]
Thus the same nonperiod conclusion holds for the integral divisor of Corollary~\ref{cor:rays}
on the variety realizing the whole family.

\end{document}